\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[margin=1.13in]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Models, twists, and Frobenius distributions over finite fields},
  pdfauthor={Axiom Math},
  pdfkeywords={Finite fields, rational points, twists, Frobenius, del Pezzo surfaces, monodromy}}
\title[Twists and Frobenius distributions]{Models, twists, and Frobenius distributions over finite fields}
\author{Axiom Math}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\numberwithin{table}{section}
\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\AAff}{\mathbb A}
\newcommand{\Qell}{\mathbb Q_\ell}
\newcommand{\Qellb}{\overline{\mathbb Q}_\ell}
\newcommand{\kb}{\bar k}
\newcommand{\pen}{\mathrm{pen}}
\newcommand{\cl}{\mathrm{cl}}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Spec}{Spec}
\DeclareMathOperator{\GL}{GL}
\DeclareMathOperator{\SL}{SL}
\DeclareMathOperator{\PGL}{PGL}
\DeclareMathOperator{\Stab}{Stab}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Bl}{Bl}
\DeclareMathOperator{\Gr}{Gr}

\DeclareMathOperator{\Gal}{Gal}
\begin{document}
\begin{abstract}
Over a finite field $\F_q$ the twists of a variety usually have different numbers of rational points, but their average is often strikingly simple. For odd $q$, an elliptic curve and its quadratic twist have $q+1$ points on average, and the binary cubic forms of a fixed nonzero discriminant have on average one zero in $\PP^1(\F_q)$. Such averages raise two questions. Which way of choosing a random twist produces them, and when is the average independent of the variety being twisted?

We prove that the average over the twists by a finite \'etale group, each weighted by the inverse of the number of automorphisms of its torsor, is the number of Frobenius-stable geometric orbits, and we characterize the smooth projective families in which this average is independent of the parameter. Giving every twist the same weight instead multiplies these weights by the numbers of rational automorphisms, and the resulting average is again a ratio of orbit counts. The two averages agree when the twisting group is abelian, but not in general.

A particularly interesting example is given by the quartic del Pezzo surfaces, the smooth intersections of two quadrics in $\PP^4$, for which the two weightings are the two natural ways of choosing a random surface. Choosing the two quadrics at random gives the first weighting, and choosing the surface at random up to isomorphism gives the second. We prove that the mean number of rational points is exactly $q^2+q+1$ for random quadrics, whereas for $q>2$ it is strictly larger for random isomorphism classes, by an amount tending to $1/3$, and that the two choices have different limiting distributions of Frobenius in the Weyl group $W(D_5)$. We also show that four is the smallest degree of a del Pezzo surface in which the two averages differ. This paper was generated by AxiomProver, an internal harness for mathematical research and discovery under development by Axiom Math.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}
Let $k=\F_q$ be a finite field with algebraic closure $\kb$, and write $N(X)\coloneqq\#X(k)$ for the number of rational points of a variety $X$ over $k$. A \emph{twist}, or \emph{form}, of $X$ is a variety over $k$ that becomes isomorphic to $X$ over $\kb$. Twists of $X$ usually have different numbers of rational points, but averages over families of twists, or over random equations, are often constants independent of $X$. This paper explains the phenomenon and determines where it fails.

In 2024 Swaminathan collected the following averages over a prime field $\F_p$ in a question on MathOverflow \cite{Sw}.
\begin{itemize}
\item For an elliptic curve $E$, the twists of its $2$-torsion subscheme $E[2]$, which are classified by $H^1(\F_p,E[2])$, have one rational point on average.
\item The binary cubic forms of a fixed nonzero discriminant have on average one zero in $\PP^1(\F_p)$.
\item An elliptic curve $E\colon y^2=f(x)$ and its quadratic twist $E'\colon dy^2=f(x)$ by a nonsquare $d$ have $p+1$ points on average, because each $x\in\F_p$ accounts for $1+\chi(f(x))$ points of $E$ and $1-\chi(f(x))$ points of $E'$, where $\chi$ is the quadratic character.
\item He expected the cubic twists $y^2=x^3+bD^2$ with $D\in\F_p^\times/(\F_p^\times)^3$ to have $p+1$ points on average as well.
\item In the discussion that followed, he reported computations suggesting that smooth quartic del Pezzo surfaces, the smooth intersections of two quadrics in $\PP^4$, have on average $p^2+p+1=N(\PP^2)$ points, and he asked whether this reflects their rationality.
\end{itemize}
His question was whether a general principle explains these averages, and whether, for a morphism $\mathfrak X\to\mathfrak S$ whose fibers over rational points are families of twists, the average over a fiber is independent of the parameter.

\subsection{Mass and stable orbits}\label{sec:mass}
Two explanations of these averages were offered in the discussion of the question. Our first theorem turns them into a general principle. R.P.\ \cite{RP} explained the elliptic example through the quotient $x\colon E\to\PP^1$ by $[-1]$, and observed that in general the rational points of a quotient $X/G$ decompose according to the twists of $X$ by cocycles with values in $G$, with extra care at branch points. Santens \cite{Sa} gave a cohomological explanation. For a commutative finite \'etale group acting on a projective variety, he combined the Lefschetz trace formula with the projector onto the invariants to express the average over all twists as the alternating sum of the traces of Frobenius on the invariant cohomology. For noncommutative groups he proposed weighting each twist by the inverse of the number of automorphisms of its torsor, and stated that this weighting again isolates the invariant cohomology.

Let $G$ be a finite \'etale group over $k$ acting on a quasi-projective $k$-variety $X$, which may be disconnected. Write $A=G(\kb)$, let $F$ denote arithmetic Frobenius $z\mapsto z^q$ and its action on geometric points, and put $\sigma=F|_A$. The twists of $X$ by $G$ are indexed by the \emph{twisting classes} $[a]\coloneqq\{ha\sigma(h)^{-1}:h\in A\}$ of elements $a\in A$, and the twist $X_a$, identified geometrically with $X$, has Frobenius $aF$. Its torsor has $|A|/|[a]|$ automorphisms over $k$ (Lemma~\ref{lem:descent}), so Santens' weighting is the \emph{mass distribution} $\mu([a])\coloneqq|[a]|/|A|$, which is uniform on classes when $A$ is abelian. A \emph{model} is a label, such as the coefficient vector of a binary cubic form, together with a set of geometric points to be counted, such as its projective zeros, and a \emph{rational model} is a Frobenius-fixed label. When a group acts transitively on the geometric models, the stabilizer of a rational base model $v$ plays the role of $A$, because a rational model $hv$ has the counts of the twist by $h^{-1}F(h)$, which lies in that stabilizer. We write $\Phi_X$ for the geometric Frobenius operator on cohomology.

\begin{theorem}\label{th:headline}
Let $G$ act on $X$ as above.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every prime $\ell\nmid q$,
\begin{equation}\label{eq:headline}
 \sum_{[a]}\mu([a])N(X_a)=\#(A\backslash X(\kb))^F=\sum_i(-1)^i\Tr\bigl(\Phi_X\mid H_c^i(X_{\kb},\Qell)^A\bigr).
\end{equation}
For fixed $(A,\sigma)$, mass is the only probability distribution on twisting classes for which the first equality holds for every action. If the geometric orbits are the fibers of an $F$-equivariant surjection $X(\kb)\to Q(\kb)$ for a $k$-variety $Q$, the mean is $N(Q)$.
\item Suppose that a smooth connected algebraic group over $k$ acts transitively on the geometric models and transports their geometric point sets, compatibly with Frobenius, and that there is a rational base model with finite geometric stabilizer $A$. If the rational counts are finite, uniform rational models induce mass on the twisting classes of $A$, and their mean is the number of Frobenius-stable $A$-orbits in the geometric point set of the base model.
\end{enumerate}
\end{theorem}

The middle term of \eqref{eq:headline} counts the geometric orbits that Frobenius maps to themselves, which makes R.P.'s quotient picture precise, and the last equality is Santens' trace formula, which he proved for commutative $G$ acting on a projective variety. Beyond his answer, the new points are the orbit form for quasi-projective varieties, the uniqueness of mass, the mean for arbitrary weights (Proposition~\ref{prop:weights}), the measure induced by equations, and the monodromy criterion (Theorem~\ref{th:familyintro}).

Every average in the list above is an instance of Theorem~\ref{th:headline}, the del Pezzo average included. The torsors of $E[2]$ form one orbit, and the binary cubic forms of fixed discriminant form one geometric orbit of $\SL_2$. On the elliptic curves the orbits of $[-1]$ and of $\mu_3$ are the fibers of $x$ and of $y$. For a quartic del Pezzo surface and odd $q$, the sign changes of the coordinates in a simultaneous diagonalization of its pencil of quadrics form a group of order $16$ whose geometric orbits are the points of $\PP^2$, and the pairs of quadratic forms with a fixed divisor of singular members, the zero divisor of $\det(sB+tC)$ for their symmetric matrices $B,C$, form one geometric orbit of $\GL_5$ (Proposition~\ref{prop:fixedpencil}). Part~(v) of the following corollary is therefore the del Pezzo average, for surfaces given by uniformly random pairs of quadratic forms.

\begin{corollary}\label{cor:four}
Suppose that $q$ is odd. The following are exact means over $k$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For any elliptic curve $E/k$, the mean number of rational points of a translation torsor of $E[2]$ is one for uniform torsor classes.
\item For uniform binary cubic coefficient vectors of any fixed nonzero discriminant, the mean number of rational projective zeros is one.
\item An elliptic curve and its nonsquare quadratic twist have mean $q+1$.
\item If $\operatorname{char}k>3$ and $b\in k^\times$, the curves $y^2=x^3+bD^2$, including the point at infinity, have mean $q+1$ for uniform $D\in k^\times/(k^\times)^3$.
\item For uniform ordered pairs of quadratic forms in five variables whose common zero locus $S\subset\PP^4_k$ is a smooth surface, the mean of $N(S)$ is $q^2+q+1$, also after fixing any occurring zero divisor of $\det(sB+tC)$, where $B,C$ are the symmetric matrices of the two forms.
\end{enumerate}
\end{corollary}

This also answers the question about rationality. The mean is $N(\PP^2)$ because the orbit space of the group of sign changes is $\PP^2$, and rationality alone would not suffice, as R.P.\ pointed out \cite{RP}, since blowing up one rational point of the plane gives a rational surface with $q^2+2q+1$ points.

\subsection{Uniform classes and rational automorphisms}\label{sec:uniformintro}
A uniformly random twisting class gives a different average as soon as $A$ is nonabelian. The binary cubic forms over $k$ of nonzero discriminant form one geometric orbit of $\GL_2$ with stabilizer $S_3$. On average they have one zero in $\PP^1(k)$, whereas their $\GL_2(k)$-orbits, which correspond to the three \'etale cubic algebras over $k$, have $4/3$ zeros on average (Proposition~\ref{prop:allcubics}). Our second principle computes such averages by applying Theorem~\ref{th:headline} to a larger action, in which $A$ also acts on itself by conjugation. For $b\in A$ we write $C_A(b)$ for its centralizer. For a finite group $W$ acting on a finite group $\mathcal A$ and a conjugacy class $C$ of $W$ we write $\#\Fix(C;\mathcal A)$ for the number of elements of $\mathcal A$ fixed by an element of $C$, and $W\backslash\mathcal A$ for the set of orbits.

\begin{theorem}\label{th:reweight}
Let $G$ act on $X$ as in Theorem~\ref{th:headline}, let $A$ act on itself by conjugation, and let Frobenius act on $A\times X(\kb)$ by $(b,x)\mapsto(\sigma(b),F(x))$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The uniform distribution on twisting classes is the mass distribution weighted by the number of automorphisms over $k$ of the torsor of $[a]$, which is the order of $C_\sigma(a)\coloneqq\{h\in A:ha=a\sigma(h)\}$, and
\begin{equation}\label{eq:reweight}
 \sum_{[a]}N(X_a)=\#\bigl(A\backslash(A\times X(\kb))\bigr)^F.
\end{equation}
The number of twisting classes is the number of $\sigma$-stable conjugacy classes of $A$, so the mean over uniformly random twisting classes is the quotient of these two orbit counts.
\item For each $\sigma$-stable conjugacy class $\mathfrak c$ of $A$ choose $b_{\mathfrak c}\in\mathfrak c$ and $g_{\mathfrak c}\in A$ with $g_{\mathfrak c}\sigma(b_{\mathfrak c})g_{\mathfrak c}^{-1}=b_{\mathfrak c}$. Then $C_A(b_{\mathfrak c})$ acts compatibly on $X(\kb)$ with the bijection $g_{\mathfrak c}F$ and the automorphism $z\mapsto g_{\mathfrak c}\sigma(z)g_{\mathfrak c}^{-1}$, and
\begin{equation}\label{eq:fibre}
 \sum_{[a]}N(X_a)=\sum_{\mathfrak c}\#\bigl(C_A(b_{\mathfrak c})\backslash X(\kb)\bigr)^{g_{\mathfrak c}F}.
\end{equation}
The term of $\mathfrak c$ does not depend on the choices, and that of the identity class is the mass mean \eqref{eq:headline}. If $A$ is abelian, or if some central element of $A$ has the same invariants as $A$ in every $H_c^i(X_{\kb},\Qell)$, then every term equals the mass mean, and the uniform and mass means coincide.
\item Let a smooth connected algebraic group $\mathcal H$ over $k$ act on a $k$-variety $\mathcal M$ with finite geometric stabilizers, and compatibly on a $k$-scheme of finite type $\mathcal Y\to\mathcal M$. The $\mathcal H(k)$-orbits of rational points in a geometric orbit with rational base point $v$ correspond to the twisting classes of the stabilizer of $v$, and the mean of $N(\mathcal Y_v)$ over uniformly random $\mathcal H(k)$-orbits of $\mathcal M(k)$ is
\begin{equation}\label{eq:burnsidegeneral}
 \frac{\sum_{h\in\mathcal H(k)}\sum_{v\in\mathcal M(k),\,hv=v}N(\mathcal Y_v)}{\sum_{h\in\mathcal H(k)}\#\{v\in\mathcal M(k):hv=v\}}.
\end{equation}
The quotient of the terms with $h=1$ is the mean over uniformly random $v\in\mathcal M(k)$.
\item In \textup{(iii)}, let a finite group $W$ act on a finite group $\mathcal A$, and let $\mathcal M^\circ\subset\mathcal M$ be an $\mathcal H$-stable open subscheme. Suppose that to each $v\in\mathcal M^\circ(k)$ is attached a conjugacy class $\kappa(v)$ of $W$, constant on $\mathcal H(k)$-orbits, such that the geometric stabilizer of $v$ with its Frobenius action is isomorphic to $\mathcal A$ with the action of an element of $\kappa(v)$. Then a uniformly random $\mathcal H(k)$-orbit lies in $\mathcal M^\circ$ and has class $C$ with probability
\begin{equation}\label{eq:frobweight}
 \frac{\#\Fix(C;\mathcal A)\cdot\#\{v\in\mathcal M^\circ(k):\kappa(v)=C\}}{\sum_{v\in\mathcal M(k)}\#\Stab_{\mathcal H(k)}(v)}.
\end{equation}
If, along a sequence of finite fields and data of this kind with the same $W$ and $\mathcal A$, the proportion of $v\in\mathcal M(k)$ that lie in $\mathcal M^\circ$ and have class $C$ tends to $|C|/|W|$ for every $C$, and $\sum_{v\in\mathcal M(k)\setminus\mathcal M^\circ(k)}\#\Stab_{\mathcal H(k)}(v)=o(\#\mathcal M(k))$, then \eqref{eq:frobweight} tends to
\[
 \frac{|C|\cdot\#\Fix(C;\mathcal A)}{|W|\cdot\#(W\backslash\mathcal A)}.
\]
\end{enumerate}
\end{theorem}

Part~(i) says that uniform classes reweight the mass distribution by the number of rational automorphisms, which is the number of automorphisms over $k$ of the twist when $A$ is its full geometric automorphism group. Parts~(iii) and~(iv) are the forms used for families of equations, where uniform classes amount to Burnside's lemma for the group of rational coordinate changes, and in the limit they reweight the monodromy distribution of Frobenius by the number of automorphisms of a general member that Frobenius fixes.

\subsection{Independence in families}
We return to the second half of the question, the dependence of the average on the parameter in a family, which Theorem~\ref{th:headline} reduces to the variation of the invariant cohomology. For smooth projective families this gives the following criterion.

\begin{theorem}\label{th:familyintro}
Let $\mathfrak f:\mathfrak X\to\mathfrak S$ be a smooth projective morphism to a smooth geometrically connected $k$-variety, with an action over $\mathfrak S$ of a finite \'etale group scheme $\mathfrak G$. For $s\in\mathfrak S(k_j)$ consider the mass mean over the twists of $\mathfrak X_s$ by $\mathfrak G_s$ over $k_j=\F_{q^j}$. These means are independent of $s\in\mathfrak S(k_j)$ for every $j\ge1$ if and only if each sheaf $(R^i\mathfrak f_*\Qellb)^{\mathfrak G}$ has trivial geometric monodromy.
\end{theorem}

The condition can fail, as Santens remarked for the quadratic twists of an abelian surface, on whose $H^2=\bigwedge^2H^1$ inversion acts trivially. The mean then differs already for $E\times E$ and $E\times E'$ (Proposition~\ref{prop:product}), but these products have further automorphisms, so their quadratic twists are not all their forms. In the next theorem the labels at a parameter are the rational points of the fiber of a morphism, each label carries an object over $\F_q$, the mean is the uniform mean over the labels, and an unmarked surface is a variety with no further structure.

\begin{theorem}\label{th:fullintro}
For every odd prime power $q$ there is a morphism of geometrically integral varieties over $\F_q$ indexing two families, one of principally polarized abelian surfaces and one of smooth projective unmarked surfaces. In each category every nonempty rational label fiber gives each form over $\F_q$ of one geometric object exactly once. In both families the mean varies with the parameter.
\end{theorem}

The families consist of the Jacobians of the genus-two curves $y^2=uf(x)$, where $u$ runs over two square classes and the six branch points have no projective symmetry, and of blow-ups of the squares of these curves in four points. Their means differ modulo two. When the labels are not twists by a common group, Theorem~\ref{th:zetaintr} tests parameter independence through the zeta functions of two auxiliary schemes.

\subsection{Examples}\label{sec:examplesintro}
Section~\ref{sec:examples} computes both means in a series of examples, ordered by dimension and summarized in Table~\ref{tab:examples}. In the upper part of the table the twisting group is abelian, or it contains a central element with the invariant cohomology of the whole group, and the two means agree by Theorem~\ref{th:reweight}(ii). In the lower part the twisting group is nonabelian or, for divisors of degree four and quartic del Pezzo surfaces, the number of its rational points varies with the Frobenius class of a general member. There the means differ, for divisors of degree four whenever $q$ is not an odd power of two, and for quartic del Pezzo surfaces whenever $q>2$.

\begin{table}[ht]
\renewcommand{\arraystretch}{1.25}
\[
\begin{array}{llll}
 \text{forms of}&A&\text{mass mean}&\text{uniform mean}\\ \hline
 \text{binary cubic forms of fixed discriminant, $q$ odd}&\mathbb Z/3&1&1\\
 \text{elliptic curves, hyperelliptic curves for odd $q$}&\Aut(C_{\kb})\ni\iota&q+1&q+1\\
 \text{smooth quadric surfaces}&\mathbb Z/2&q^2+q+1&q^2+q+1\\
 \text{del Pezzo surfaces of degree $2$ or $1$}&\Aut(S_{\kb})\ni\iota&q^2+q+1&q^2+q+1\\ \hline
 \text{\'etale algebras of degree $n\ge3$}&S_n&1&\sum_{j<n}\mathrm p(j)/\mathrm p(n)\\
 \text{binary cubic forms}&S_3&1&4/3\\
 \text{reduced divisors of degree $4$ on $\PP^1$}&(\mathbb Z/2)^2&1&1+O(q^{-1})\\
 \text{del Pezzo surfaces of degree $6$}&D_{12}&q^2+q+1&q^2+1+4q/3\\
 \text{del Pezzo surfaces of degree $5$}&S_5&q^2+q+1&q^2+1+12q/7\\
 \text{del Pezzo surfaces of degree $4$}&(\mathbb Z/2)^4&q^2+q+1&\text{Theorem~\ref{th:quartic}\ref{item:classes}}
\end{array}
\]
\caption{Mean numbers of rational points under mass and under uniform twisting classes. The column $A$ gives the twisting group, or that of a general member, $\iota$ is a central involution, $D_{12}$ is the dihedral group of order $12$, and $\mathrm p$ is the partition function.}\label{tab:examples}
\end{table}

The degree-five del Pezzo surface is the simplest case in which the two means differ. All such surfaces are isomorphic over $\kb$ with automorphism group $S_5$, and the seven conjugacy classes of $S_5$ give the seven isomorphism classes over every finite field. A surface whose Frobenius class fixes $e$ of the five letters has $q^2+1+eq$ points, so mass gives $q^2+q+1$, while the seven classes, with $12$ fixed points in total, give $q^2+1+12q/7$ (Proposition~\ref{prop:dp5}). Quartic del Pezzo surfaces, our main application, form instead a two-dimensional family.

\subsection{Quartic del Pezzo surfaces}\label{sec:quarticintro}
For odd $q$, Theorem~\ref{th:headline} accounts for the mean over pencils through Corollary~\ref{cor:four}(v). In terms of isomorphism classes of the surfaces $S$ of Corollary~\ref{cor:four}(v), uniform pencils weight each class by $1/|\Aut_kS|$, the inverse of the number of its automorphisms over $k$. Choosing a uniformly random isomorphism class is the other sampling rule, and by Theorem~\ref{th:reweight}(i) it reweights the pencils by $|\Aut_kS|$.

A smooth quartic del Pezzo surface $S$ over $k$ is anticanonically a smooth intersection of two quadrics in $\PP^4_k$. Over $\kb$ exactly five members of its pencil of quadrics are singular, and they form a reduced divisor of degree five on the parameter line, the \emph{singular divisor}. Each singular member is a cone over a smooth quadric surface, and each closed point of the singular divisor carries a sign recording whether Frobenius, over its residue field, preserves or exchanges the two rulings of that quadric surface. Frobenius acts on the geometric Picard group through the Weyl group $W(D_5)$ of order $1920$ \cite[\S1.3]{BFL}, \cite[Theorem~23.9]{Manin}, the group of even signed permutations of five letters, and the degrees and signs of the closed points of the singular divisor give the signed cycle type of the resulting conjugacy class $\kappa(S)$ (Lemma~\ref{lem:frobclass}). Its trace $a(S)$ satisfies $N(S)=q^2+a(S)q+1$, and the possible traces are determined in \cite[Theorem~1.3]{BFL}. For a conjugacy class $C$ we write $m(C)$ for the number of cycles, including fixed points, of its image in $S_5$, so that $m(\kappa(S))$ is the number of closed points of the singular divisor.

We write $\Pr_{\pen}$ for probabilities with respect to a uniform pencil of quadrics in $\PP^4_k$ whose base locus $S$ is smooth of dimension two, and $\Pr_{\cl}$ for the uniform probability on $k$-isomorphism classes of smooth quartic del Pezzo surfaces. Over $\kb$ the surface contains sixteen lines, on which the sixteen geometric automorphisms inducing the identity on its pencil act simply transitively. They form the automorphism group of a general surface, Frobenius permutes them through the image of $\kappa(S)$ in $S_5$, and exactly $2^{m(\kappa(S))-1}$ of them are defined over $k$. These automorphisms fall into three orbits under $W(D_5)$, so Theorem~\ref{th:reweight}(iv) predicts the factor $2^{m(C)-1}/3$ in the next theorem. The forms of $S$ are classified by the singular divisor with a sign on each closed point, the signs having product one, up to the action of $\PGL_2(k)$ on the parameter line (Lemma~\ref{lem:signs}). Counting these classes directly proves the following two theorems, with Burnside's lemma in the form of Theorem~\ref{th:reweight}(iii) for the uniform classes.

\begin{theorem}\label{th:distributions}
For every conjugacy class $C$ of $W(D_5)$,
\[
 \Pr_{\pen}\bigl(\kappa(S)=C\bigr)=\frac{|C|}{1920}+O(q^{-1}),\qquad
 \Pr_{\cl}\bigl(\kappa(S)=C\bigr)=\frac{2^{m(C)-1}}{3}\cdot\frac{|C|}{1920}+O(q^{-1}),
\]
with absolute implied constants. The limiting distributions of $a(S)$ are
\[
\renewcommand{\arraystretch}{1.2}
\begin{array}{c|rrrrrrrr}
 a&-2&-1&0&1&2&3&4&6\\ \hline
 1920\lim\Pr_{\pen}(a(S)=a)&25&80&420&864&430&80&20&1\\
 360\lim\Pr_{\cl}(a(S)=a)&15&20&90&104&100&20&10&1
\end{array}
\]
and both have mean $1$, with variances $1$ and $5/3$, respectively.
\end{theorem}

A split surface, on which Frobenius acts trivially, is therefore $16/3$ times as likely in the limit under uniform classes. The limit in the first formula is the case $d=4$ of \cite[Theorem~1.7]{BFL}, and in degrees $d\le3$ Banwait, Fit\'e and Loughran prove that the unweighted law is the same \cite[Theorem~1.9]{BFL}. Degree four is therefore the smallest degree in which the two laws differ. A general del Pezzo surface of degree three has no nontrivial automorphisms, and one of degree two or one has only its Geiser or Bertini involution, which Frobenius fixes, so the weight in Theorem~\ref{th:reweight}(iv) is constant in these degrees, whereas in degree four Frobenius permutes the sixteen automorphisms of a general surface. Both limiting laws of $a(S)$ have mean one, so both means of $N(S)$ are $q^2+q+1+o(q)$, and the exact counts of Proposition~\ref{prop:exact} give the exact means. For odd $q$ the mean over pencils in Theorem~\ref{th:quartic}\ref{item:models} below is Corollary~\ref{cor:four}(v). The classification extends it to every $q$ and adds the variance, and everything else in Theorems~\ref{th:distributions} and~\ref{th:quartic} comes from the classification. A geometric family consists of the $k$-isomorphism classes of surfaces that become isomorphic over $\kb$ to one fixed surface, and brackets $[\,\cdot\,]$ denote indicators.

\begin{theorem}\label{th:quartic}
Put $P\coloneqq q^2+q+1=N(\PP^2)$. Over every finite field $k=\F_q$ the following hold for smooth quartic del Pezzo surfaces $S$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item\label{item:models} For uniform pencils, for uniform ordered bases of pencils, and for the weight $1/|\Aut_kS|$ on $k$-isomorphism classes, $N(S)$ has mean $P$ and variance $q^2$. The mean is $P$ in every geometric family and after fixing the divisor of singular members up to rational projective equivalence.
\item\label{item:classes} For the uniform distribution on $k$-isomorphism classes, the mean of $N(S)$ in every geometric family is at least $P$, with strict inequality in some family if and only if $q>2$. Globally it is $P+qB_q/\mathcal N_q$, where $\mathcal N_q$ is the number of classes and
\begin{equation}\label{eq:global}
\begin{aligned}
 D_q&=2[5\mid q-1]+2[5\mid q+1]+[5\mid q],\\
 B_q&=q-2+2[4\mid q-1]+D_q,\\
 \mathcal N_q&=q(3q-1)+3q-4+[2\mid q]+4[3\mid q-1]+2[3\mid q+1]+4[4\mid q-1]+D_q.
\end{aligned}
\end{equation}
In particular the global excess $qB_q/\mathcal N_q$ is positive exactly when $q>2$, and it tends to $1/3$ as $q\to\infty$.
\item\label{item:lines} The number of rational lines on $S$ is $0$ or $2^{m-1}$, where $m$ is the number of Galois orbits of singular members of the pencil. It has mean one for pencils, also after fixing the divisor of singular members up to rational projective equivalence, and the probability that $S$ contains a rational line tends to $63/128$ for pencils and to $1/3$ for uniform classes.
\end{enumerate}
\end{theorem}

Over $\F_5$, for instance, the class mean is $31+15/44$ (Table~\ref{tab:small}). Both means rest on the identity that $N(S)-P$ is $q$ times the sum of the signs at the rational points of the singular divisor (Lemma~\ref{lem:points}). These signs cancel under pencils. Uniform classes weight each surface in proportion to $|\Aut_kS|$, which is $2^{m-1}$ times the order of a group of rational projective symmetries of the singular divisor (Lemma~\ref{lem:signs}), and the excess comes only from the rare surfaces with nontrivial projective symmetry.

\subsection{Method of proof}
The general theorems and the del Pezzo theorems rest on different ideas. The basic cancellation in Theorem~\ref{th:headline} takes place on a single geometric orbit. For a point in a stable orbit, the elements returning its Frobenius image to it form a coset of its stabilizer, whose size grows exactly as the orbit shrinks, so under mass every stable orbit contributes one. Theorem~\ref{th:reweight} applies the same count to $A\times X$, whose stable orbits lie over the Frobenius-stable conjugacy classes of $A$, and over each class they are the stable orbits of a centralizer. The monodromy criterion combines purity, Chebotarev density and Deligne's semisimplicity theorem. For quartic del Pezzo surfaces the classification by signed divisors reduces uniform classes to orbits of sign choices under projectivities, which Burnside's lemma expresses through the projectivities of each order.

\subsection{Relation to previous work}
The averaging principle belongs to the tradition of the Cauchy--Frobenius lemma and of point counts on quotient stacks. Section~\ref{sec:orbit} compares it with the earlier results of Guralnick, Tucker and Zieve, Walton, Behrend, Sun, Groechenig, Wyss and Ziegler, and Bergstr\"om, Howe, Lorenzo Garc\'ia and Ritzenthaler. For \'etale algebras the total mass is the unramified term of Bhargava's mass formula, and the other examples of Section~\ref{sec:examples} are compared there with the work of Das and of Zaitsev. Earlier work on quartic del Pezzo surfaces over finite fields, and on the average number of lines on del Pezzo surfaces, is discussed in Sections~\ref{sec:pencils} and~\ref{sec:global}.

\subsection{Organization}
Sections~\ref{sec:orbit} and~\ref{sec:model} prove Theorem~\ref{th:headline}, and Section~\ref{sec:reweight} proves Theorem~\ref{th:reweight}. Section~\ref{sec:families} proves the monodromy criterion and constructs the families whose mean varies. Section~\ref{sec:examples} works out the examples, including the first four parts of Corollary~\ref{cor:four}. Section~\ref{sec:pencils} proves Corollary~\ref{cor:four}(v), and Sections~\ref{sec:forms} and~\ref{sec:global} classify the forms of quartic del Pezzo surfaces and count them. Appendix~\ref{sec:inc} gives the zeta-function test, and Appendix~\ref{sec:tables} the numbers of classes over small fields.
\section{Twisting classes and stable orbits}\label{sec:orbit}
This section reduces a mean over forms to a mean of fixed-point counts on one geometric space, computes the contribution of each orbit, and proves Theorem~\ref{th:headline}(i).

Throughout the paper, all forms and isomorphisms over $k$ respect the structures specified in each case. For a $k$-variety $X$ we write $\Aut(X_{\kb})$ for its group of geometric automorphisms and $\Aut_kX=\Aut(X_{\kb})^F$ for the subgroup of automorphisms defined over $k$, the group of rational points of the automorphism group scheme when that scheme is finite \'etale. We write $k_m\coloneqq\F_{q^m}$, $N_m(\mathcal W)\coloneqq\#W(k_m)$, and
\[
 Z(\mathcal W,z)\coloneqq\exp\Bigl(\sum_{m\ge1}N_m(\mathcal W)\frac{z^m}{m}\Bigr)
\]
for the zeta function of a separated finite-type $k$-scheme $W$.

The reduction of this section identifies each form geometrically with one fixed object, on which its Frobenius becomes a twisted Frobenius map. The forms may be sampled through labels, such as coefficient vectors, with repetitions and weights. A sample at a parameter $s$ in a finite parameter set $S_0$ is a finite list $I_s$ of labels, possibly with repetitions, with a finite-type $k$-scheme $X_{s,t}$ and a real weight $w_{s,t}\ge0$ attached to each $t\in I_s$. The total weight, the weighted point count and the mean are
\begin{equation}\label{eq:totals}
 b_s\coloneqq\sum_{t\in I_s}w_{s,t},\qquad
 a_s\coloneqq\sum_{t\in I_s}w_{s,t}N(X_{s,t}),\qquad
 M_s\coloneqq a_s/b_s\quad(b_s>0).
\end{equation}
Fix a parameter of positive total weight, omit its index, and suppose that the $X_t$ are forms of a finite-type $k$-scheme $X$. Choose geometric isomorphisms $\phi_t:X_{\kb}\to (X_t)_{\kb}$ and put $a_t\coloneqq\phi_t^{-1}F(\phi_t)$, where $F$ acts on coefficients. Applying Frobenius to both the coefficients of $\phi_t$ and its argument gives
\begin{equation}\label{eq:transport}
 F(\phi_t(x))=\phi_t(a_tF(x)),\qquad
 M=\sum_t\frac{w_t}{b}\#\Fix(a_tF;X(\kb)),
\end{equation}
since $\phi_t(x)$ is rational precisely when $a_tF(x)=x$. Only the given forms enter, so $\Aut(X_{\kb})$ may be infinite. If several geometric types occur, we take the mean separately for each type and combine the answers in proportion to their total weights.

\subsection{Finite twisting data}
Let $A$ be a finite group with an automorphism $\sigma$. An algebraic action of $A$ on $X_{\kb}$ is compatible if applying $F$ to the coefficients of the automorphism for $a$ gives the automorphism for $\sigma(a)$, so that in particular $F(ax)=\sigma(a)F(x)$. Equivalently, the action is defined over $k$ for the finite \'etale group $G$ with geometric points $A$ and Frobenius $\sigma$. The action may have a kernel. We write $H^1(k,G)$ for the pointed set of isomorphism classes of right $G$-torsors. This description of $H^1(k,G)$ and of the Frobenius of a twist, and the weighting by inverse torsor automorphisms, which is mass by \eqref{eq:mass}, appear in the answer of Santens \cite{Sa}.

\begin{lemma}\label{lem:descent}
For a compatible action on a quasi-projective variety $X/k$, every $a\in A$ is the value at $F$ of a continuous cocycle, and the elements of $H^1(k,G)$ correspond to the twisted conjugacy classes $[a]$. The associated forms satisfy
\begin{equation}\label{eq:twisted}
 N(X_a)=n_a\coloneqq\#\Fix(aF;X(\kb)).
\end{equation}
The mass of a class is
\begin{equation}\label{eq:mass}
 \mu([a])=\frac{|[a]|}{|A|}=\frac{1}{|C_\sigma(a)|},\qquad
 C_\sigma(a)\coloneqq\{h\in A:ha=a\sigma(h)\},
\end{equation}
where $C_\sigma(a)$ is the rational automorphism group of the right torsor. In particular mass is uniform on classes if $A$ is abelian.

At a parameter $s$ with $b_s>0$, assign each label $t$ to a class $C=[a]$ for which $X_{s,t}\simeq_k X_a$ or, more generally, $N(X_{s,t})=n_a$, and put $\eta_s(C)\coloneqq b_s^{-1}\sum_{t\mapsto C}w_{s,t}$. For every probability distribution $\nu_s$ on $A$ with class totals $\eta_s$,
\begin{equation}\label{eq:lift}
 M_s=\sum_{a\in A}\nu_s(a)n_a.
\end{equation}
\end{lemma}
\begin{proof}
A finite \'etale $k$-scheme is described by a finite set with a Frobenius permutation, in which a cycle of length $d$ corresponds to $\Spec k_d$, so group structures and torsor actions may be described on these sets. Arithmetic Frobenius topologically generates $\Gal(\kb/k)$, so a continuous cocycle is determined by its value at $F$. To realize a given value $a$, let $d$ be the order of $(a,\sigma)$ in $A\rtimes\langle\sigma\rangle$. The homomorphism sending $F$ to $(a,\sigma)$ factors through $\Gal(k_d/k)$, and its first component is a cocycle with the required value.

Choosing a geometric point of a right torsor identifies it with the regular right $A$-set, and in these coordinates Frobenius takes the form $x\mapsto a\sigma(x)$. Every equivariant change of coordinates is left multiplication by some $h$, which replaces the coefficient by $ha\sigma(h)^{-1}$. The stabilizer is therefore $C_\sigma(a)$, the automorphism group over $k$, and orbit-stabilizer gives \eqref{eq:mass}. The masses sum to one because the classes partition $A$, and for abelian $A$ all stabilizers equal $A^\sigma$.

The compatible action carries the cocycle to one in $\Aut(X_{\kb})$. For a quasi-projective variety, forms split by a Galois extension correspond to continuous $H^1$ of the automorphisms over that extension \cite[Theorem~4.5.2]{Poonen}. In the convention of \cite[Remark~4.5.4]{Poonen} we may therefore choose $\phi:X_{\kb}\to(X_a)_{\kb}$ with $\phi^{-1}F(\phi)$ equal to the action of $a$, and \eqref{eq:twisted} follows from \eqref{eq:transport}. Changing $a$ to $ha\sigma(h)^{-1}$ conjugates $aF$ by $h$. Hence $n_a$ depends only on the class, and summing first within each class proves \eqref{eq:lift}.
\end{proof}

Distinct classes may give $k$-isomorphic objects once the identification with $X$ is forgotten, for instance when $A$ is a proper subgroup of the automorphism group. When $A$ is the full finite geometric automorphism group in a category with effective descent, the classes parametrize all forms in that category, and the rational automorphisms of a form are the geometric automorphisms commuting with $aF$, again $C_\sigma(a)$. For a subgroup or a nonfaithful action neither assertion follows from the torsor calculation.

\subsection{The contribution of one orbit}
The orbit calculation is set-theoretic. Let $A$ act on a possibly infinite set $\Omega$ with a bijection $F$ satisfying $F(ax)=\sigma(a)F(x)$, and assume $n_a\coloneqq\#\Fix(aF;\Omega)<\infty$ for every $a\in A$. Write $A_x$ for the stabilizer of $x$.

\begin{theorem}\label{th:orbits}
Suppose the labels at $s$ have positive total weight and counts $n_a$ in their assigned classes, as in Lemma~\ref{lem:descent}. Write $\eta=\eta_s$ and $\rho(a)\coloneqq\eta([a])/\mu([a])$. In each $F$-stable $A$-orbit $O$ choose $x\in O$ and $a_0$ such that $a_0F(x)=x$. Then
\begin{equation}\label{eq:weighted}
 M_s=\sum_{FO=O}B_\eta(O),\qquad B_\eta(O)\coloneqq\frac{1}{|A_x|}\sum_{a\in A_xa_0}\rho(a).
\end{equation}
For $\eta=\mu$ this becomes
\begin{equation}\label{eq:orbit}
 M_s=\frac1{|A|}\sum_{a\in A}n_a=\#(A\backslash\Omega)^F.
\end{equation}
The mass distribution is the unique class distribution giving the stable-orbit count for every compatible action, even if one tests only finite \'etale examples. If $D\le A$ is $\sigma$-stable and $c\in A$ normalizes $D$, the distribution on classes induced by a uniform element of $Dc$ gives the mean $\#(D\backslash\Omega)^{cF}$.
\end{theorem}
\begin{proof}
By \eqref{eq:lift} we may distribute the probability of each class equally among its elements, so that $a$ receives probability $\rho(a)/|A|$. Give this weight to each pair $(a,x)$ with $aF(x)=x$. These pairs are finite in number, and $x$ occurs in such a pair exactly when its orbit is stable. For the chosen $x$ the possible elements are precisely $A_xa_0$, and for $hx$ they form $h(A_xa_0)\sigma(h)^{-1}$. Since twisted conjugation preserves the weights, every point of $O$ contributes the same total, and multiplication by $|O|=|A|/|A_x|$ gives \eqref{eq:weighted}. For mass the density $\rho$ is identically one, so every stable orbit contributes one. For the coset assertion, apply this case to $D$ with the bijection $cF$, whose compatible automorphism is $d\mapsto c\sigma(d)c^{-1}$.

To determine a single class probability, fix $c\in A$ and give the left regular $A$-set the Frobenius permutation $x\mapsto\sigma(x)c^{-1}$. This permutation is compatible, so the example is finite \'etale, and its orbit space is a singleton. The fixed-point equation becomes $a=xc\sigma(x)^{-1}$, with $|C_\sigma(c)|$ solutions for $a\in[c]$ and none otherwise. A mean of one forces $\eta([c])=1/|C_\sigma(c)|=\mu([c])$.
\end{proof}

For an arbitrary distribution the contribution of a stable orbit depends on how the distribution weights the elements that return a Frobenius image to its starting point.

\begin{proposition}\label{prop:weights}
Let $G$ act on a quasi-projective $k$-variety $X$ and let $\eta$ be any distribution on twisting classes. Choose $x_O$ in each Frobenius-stable geometric orbit $O$, and put $D_O\coloneqq\{a\in A:aF(x_O)=x_O\}$. Then
\[
 \sum_{[a]}\eta([a])N(X_a)
 =\sum_{FO=O}\frac{1}{|D_O|}\sum_{a\in D_O}\frac{\eta([a])}{\mu([a])}.
\]
\end{proposition}
\begin{proof}
This is \eqref{eq:weighted} for $\Omega=X(\kb)$, since $D_O$ is a right coset of the stabilizer of $x_O$.
\end{proof}

The regular example in the proof of Theorem~\ref{th:orbits}, the left regular $A$-set with Frobenius $x\mapsto\sigma(x)c^{-1}$, shows how far other distributions can be from the orbit count. For the constant group $S_3$ and $c=1$ it has mean $(6+0+0)/3=2$ under uniform classes, against one under mass. In general the correction to the stable-orbit count is $\sum_{FO=O}(B_\eta(O)-1)$. Other distributions are ratios of orbit counts. Let $\Omega'$ be a compatible $A$-set with finite $r_a\coloneqq\#\Fix(aF;\Omega')$. For class probabilities proportional to $\mu([a])r_a$, with positive normalizing sum, the diagonal action has fixed-point counts $r_an_a$, and \eqref{eq:orbit} gives
\begin{equation}\label{eq:aux}
 M=\frac{\#(A\backslash(\Omega'\times\Omega))^F}{\#(A\backslash \Omega')^F}.
\end{equation}
For $\Omega'=A$ with the conjugation action and Frobenius $\sigma$, $r_a=|C_\sigma(a)|$ cancels the mass and the classes are uniform, which is the starting point of Section~\ref{sec:reweight}. For the regular example attached to $c$, the product $\mu([a])r_a$ is the indicator of $[a]=[c]$, so disjoint unions of these examples realize every rational class distribution.

\subsection{Cohomological traces}
Fix a prime $\ell\nmid q$. For a separated scheme $\mathcal W$ of finite type over $k$, the compact-support trace formula \cite[Theorem~64.20.5, Tag 03V2]{Stacks} gives
\begin{equation}\label{eq:traceformula}
 N_m(\mathcal W)=\sum_i(-1)^i\Tr\bigl(\Phi_{\mathcal W}^m\mid H_c^i(\mathcal W_{\kb},\Qell)\bigr),
\end{equation}
where $\Phi_{\mathcal W}$ is pullback by the base change of the $q$-power Frobenius morphism $\pi_{\mathcal W}$, whose $m$-th iterate is the Frobenius morphism for $k_m$. The cohomology groups are finite dimensional and vanish outside $0\le i\le2\dim \mathcal W$. Put $H^i\coloneqq H_c^i(X_{\kb},\Qell)$.

\begin{proposition}\label{prop:trace}
Let $X_t$ be a finite sample of forms of a separated finite-type $k$-scheme $X$, with $\phi_t,a_t$ as in \eqref{eq:transport}. For nonnegative rational weights $r_t$ summing to one, put $P_i\coloneqq\sum_t r_t a_t^*$ on $H^i$. Then
\begin{equation}\label{eq:weightedtrace}
 M=\sum_i(-1)^i\Tr(\Phi_X P_i\mid H^i).
\end{equation}
For a compatible algebraic action of a finite group $A$, rational probability distributions on $A$ with the same class totals give the same average twisted trace in each degree. For the mass distribution the mean is
\begin{equation}\label{eq:invariant}
 M=\sum_i(-1)^i\Tr(\Phi_X\mid (H^i)^A).
\end{equation}
\end{proposition}
\begin{proof}
The $q$-power morphism is finite, since on an affine chart the coordinate ring is generated over the image of the power map by the monomials in finitely many algebra generators with every exponent less than $q$. Hence all the maps along which we pull back are proper and pullback on compactly supported cohomology is functorial. Raising both coordinates and coefficients to the $q$-th power gives $\pi_{X_t}\phi_t=F(\phi_t)\pi_X=\phi_t a_t\pi_X$, so Frobenius pullback on the form becomes $\Phi_Xa_t^*$ on $H^i$, and linearity of the trace in \eqref{eq:traceformula} proves \eqref{eq:weightedtrace}.

For the finite action we have $\pi_X h=\sigma(h)\pi_X$. If $a'=ha\sigma(h)^{-1}$, then $a'\pi_X=h(a\pi_X)h^{-1}$, and contravariance gives $\Phi_X(a')^*=(h^{-1})^*(\Phi_Xa^*)h^*$. The twisted operators for two representatives are similar, so their traces agree degree by degree. Under mass, distributing each class probability uniformly within its class gives the operator $R_i\coloneqq|A|^{-1}\sum_{a\in A}a^*$. It satisfies $h^*R_i=R_i$ for every $h$ and fixes each invariant vector, so it is a projector onto $(H^i)^A$. Summing $h^*\Phi_X=\Phi_X\sigma(h)^*$ over $h$ shows that $R_i$ commutes with $\Phi_X$, which proves \eqref{eq:invariant}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:headline}\textup{(i)}]
Apply Lemma~\ref{lem:descent} and Theorem~\ref{th:orbits} to $\Omega=X(\kb)$. Each $n_a$ is finite by \eqref{eq:twisted}, and a surjection as in the statement identifies the stable orbits with $Q(\kb)^F=Q(k)$. The trace form is \eqref{eq:invariant}.
\end{proof}

Theorem~\ref{th:headline} belongs to the tradition of the Cauchy--Frobenius lemma. Guralnick, Tucker and Zieve \cite[Lemma~4.2]{GTZ} count the orbits stable under a generator of a cyclic quotient by averaging fixed points over its coset. For a constant finite abelian group of rational automorphisms of a quasi-projective variety, Walton \cite[\S3, Proposition~3.8 and Theorem~1.6]{Walton} obtains the quotient count by averaging over cocycles. The normalization by torsor automorphisms is the mass formula for the classifying stack \cite[\S2.3, Proposition~2.3.2 and Corollaries~2.3.3--2.3.4]{Behrend}. The left side of \eqref{eq:headline} is the inverse-automorphism point count of the quotient stack $[X/G]$, so the trace formula in \eqref{eq:headline} also follows from the trace formula for stacks \cite[Theorem~1.1]{Sun} and the identification of the cohomology of $[X/G]$ with $H_c^i(X_{\kb},\Qell)^A$. For constant abelian groups, Groechenig, Wyss and Ziegler \cite[\S4.2]{GWZ} express the count of a quotient stack as an average over twists, and for the twists of a curve, weighted sums of every power of the Frobenius trace are traces against the projector onto invariants \cite[proof of Proposition~3.1]{BHLR}. The pairing of a del Pezzo surface of degree two with its Geiser twist by Banwait, Fit\'e and Loughran \cite[Lemma~4.2]{BFL} is the case $G=\mathbb Z/2$ of Theorem~\ref{th:headline}, with orbit space $\PP^2$.

In \eqref{eq:invariant}, equality of signed invariant spectra suffices for equality of the means. If the odd invariant groups vanish and the only eigenvalue in degree $2j$ is $q^j$, with multiplicity $m_j$, the mean is $\sum_jm_jq^j$.

Over $k_m$, mass averages all $aF^m$ with group automorphism $\sigma^m$, and the trace on the same invariant spaces is that of $\Phi_X^m$. Base change of a fixed list instead retains its labels and weights, and the composites
\begin{equation}\label{eq:iterate}
 (aF)^m=a\sigma(a)\cdots\sigma^{m-1}(a)F^m
\end{equation}
need not have the mass distribution over $k_m$.

\section{The multiplicity of rational models}\label{sec:model}
This section determines the distribution on twisting classes induced by choosing a rational model uniformly, and proves Theorem~\ref{th:headline}(ii). As in the introduction, a model is a label together with a set of geometric points to be counted, and a rational model is a Frobenius-fixed label. For binary cubic forms the labels are coefficient vectors and $\SL_2$ changes coordinates on them. For quartic del Pezzo surfaces the labels are pairs of quadratic forms, on which $\GL_5$ acts. The multiplicities are the numbers of lifts to the group of coordinate changes, and we first allow the possibility that only some twisting classes occur.

\begin{theorem}\label{th:models}
Let a group $H$ with automorphism $F$ and finite fixed subgroup $H^F$ act transitively on a set of models with a compatible Frobenius permutation. Fix a rational model $v$ with finite stabilizer $A$, and put $\sigma=F|_A$. Suppose that $H$ acts on the union of the geometric point sets over the models, carrying fibers to fibers, with $F(hx)=F(h)F(x)$, and that the fiber over each rational model has finitely many fixed points. Put
\[
 A_0\coloneqq A\cap\{h^{-1}F(h):h\in H\}.
\]
Uniform sampling of the rational models induces the pushforward to classes of the uniform distribution on $A_0$. There are $|H^F||A_0|/|A|$ rational models, and each attainable class $[a]$ corresponds to one $H^F$-orbit of size $|H^F|/|C_\sigma(a)|$.

If $H=\mathcal H(\kb)$ for a smooth connected algebraic group $\mathcal H/k$ with ordinary Frobenius, then $A_0=A$ and the mean is the stable-orbit count \eqref{eq:orbit} on the fiber at $v$.
\end{theorem}
\begin{proof}
The model $hv$ is rational precisely when $a=h^{-1}F(h)$ belongs to $A$. For a point $x$ above $v$ we then have $F(hx)=haF(x)$, so transport by $h$ identifies the count above $hv$ with $n_a$. For fixed attainable $a$, any two solutions of $F(h)=ha$ differ by left multiplication by an element of $H^F$, so each element of $A_0$ has $|H^F|$ lifts.

On the other hand, each model has $|A|$ lifts, and replacing $h$ by $hu$ for $u\in A$ changes the coefficient to $u^{-1}a\sigma(u)$. Thus $A_0$ is a union of classes. Two lifts with coefficients in the same class can be adjusted on the right to have the same coefficient, after which they differ on the left by $H^F$, and conversely left multiplication by $H^F$ preserves the coefficient. Dividing the lift counts by $|A|$ gives the asserted total and $|H^F||[a]|/|A|=|H^F|/|C_\sigma(a)|$ models in the orbit for $[a]$.

In the algebraic case, Lang's theorem \cite[Theorem~5.12.19(a)]{Poonen} gives $H^1(k,\mathcal H)=1$, so the cocycle of Lemma~\ref{lem:descent} with value $a\in A$, pushed into $\mathcal H(\kb)$, is a coboundary. Thus $a=h^{-1}F(h)$ for some $h$ and $A_0=A$. Every twisted count is finite by transport, and Theorem~\ref{th:orbits} gives the mean.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:headline}\textup{(ii)}]
In the algebraic case of Theorem~\ref{th:models}, a class has probability $|[a]|/|A|$, which is \eqref{eq:mass}.
\end{proof}

When several geometric model orbits contain rational labels, each mean is weighted in proportion to its number of rational labels, and equal weights on the rational orbits need not give this.

\section{Reweighting by rational automorphisms}\label{sec:reweight}
This section proves Theorem~\ref{th:reweight}. We first prove its set-theoretic form and its form for traces, in the setting of Theorem~\ref{th:orbits}, where $A$ acts compatibly on a set $\Omega$ with the bijection $F$ and all $n_a$ are finite.

\begin{proposition}\label{prop:reweightsets}
Let $A$ act on $A\times\Omega$ by $h\cdot(b,x)=(hbh^{-1},hx)$, with the bijection $(b,x)\mapsto(\sigma(b),F(x))$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item The sum of $n_a$ over the twisting classes is $\#(A\backslash(A\times\Omega))^F$.
\item With $\mathfrak c$, $b_{\mathfrak c}$ and $g_{\mathfrak c}$ as in Theorem~\ref{th:reweight}\textup{(ii)}, the group $C_A(b_{\mathfrak c})$ acts compatibly on $\Omega$ with the bijection $g_{\mathfrak c}F$ and the automorphism $z\mapsto g_{\mathfrak c}\sigma(z)g_{\mathfrak c}^{-1}$, and
\[
 \sum_{[a]}n_a=\sum_{\mathfrak c}\#\bigl(C_A(b_{\mathfrak c})\backslash\Omega\bigr)^{g_{\mathfrak c}F}.
\]
\end{enumerate}
\end{proposition}
\begin{proof}
The action on $A\times\Omega$ is compatible, because $F(h\cdot(b,x))=(\sigma(h)\sigma(b)\sigma(h)^{-1},\sigma(h)F(x))=\sigma(h)\cdot F(b,x)$. The fixed points of $aF$ are the pairs $(b,x)$ with $a\sigma(b)a^{-1}=b$ and $aF(x)=x$. The first condition says that $b\in C_\sigma(a)$, so there are $|C_\sigma(a)|n_a$ fixed points. By \eqref{eq:orbit} and \eqref{eq:mass},
\[
 \#\bigl(A\backslash(A\times\Omega)\bigr)^F=\frac1{|A|}\sum_{a\in A}|C_\sigma(a)|\,n_a=\sum_{[a]}\mu([a])\,|C_\sigma(a)|\,n_a=\sum_{[a]}n_a,
\]
since $n_a$ and $|C_\sigma(a)|$ depend only on the class of $a$. This proves (a).

The projection to the first factor carries $A$-orbits to conjugacy classes and $F$-stable orbits to $\sigma$-stable classes. Fix a $\sigma$-stable class $\mathfrak c$ and write $b=b_{\mathfrak c}$ and $g=g_{\mathfrak c}$. Every orbit above $\mathfrak c$ meets $\{b\}\times\Omega$, and $(b,x)$ and $(b,x')$ lie in one orbit exactly when $x'\in Zx$, so the orbits above $\mathfrak c$ correspond to the $C_A(b)$-orbits on $\Omega$. The element $g$ carries $F(b,x)=(\sigma(b),F(x))$ to $(b,gF(x))$, so an orbit is $F$-stable exactly when the corresponding $C_A(b)$-orbit is stable under $gF$. For $z\in C_A(b)$ the element $g\sigma(z)g^{-1}$ commutes with $g\sigma(b)g^{-1}=b$, and $gF(zx)=(g\sigma(z)g^{-1})\,gF(x)$, which is the asserted compatibility. The resulting count is the number of $F$-stable orbits above $\mathfrak c$, so it does not depend on the choice of $b$ and $g$. Summing over $\mathfrak c$ and applying (a) proves (b).
\end{proof}

The same fibration holds for traces. Let $V$ be a finite-dimensional vector space over a field of characteristic zero on which $A$ acts by operators $h^*$ with $(hh')^*=h'^*h^*$, and let $\Phi$ be an invertible operator with $h^*\Phi=\Phi\sigma(h)^*$ for all $h\in A$. These are the relations satisfied by pullback on $H_c^i(X_{\kb},\Qell)$ in the proof of Proposition~\ref{prop:trace}.

\begin{lemma}\label{lem:tracefibre}
The trace of $\Phi a^*$ depends only on the twisting class of $a$. For $\mathfrak c$, $b_{\mathfrak c}$ and $g_{\mathfrak c}$ as above, the operator $\Phi g_{\mathfrak c}^*$ preserves $V^{C_A(b_{\mathfrak c})}$,
\begin{equation}\label{eq:centralizertrace}
 \frac1{|C_A(b_{\mathfrak c})|}\sum_{z\in C_A(b_{\mathfrak c})}\Tr\bigl(\Phi(zg_{\mathfrak c})^*\bigr)=\Tr\bigl(\Phi g_{\mathfrak c}^*\mid V^{C_A(b_{\mathfrak c})}\bigr),
\end{equation}
and
\[
 \sum_{[a]}\Tr(\Phi a^*)=\sum_{\mathfrak c}\Tr\bigl(\Phi g_{\mathfrak c}^*\mid V^{C_A(b_{\mathfrak c})}\bigr),
\]
where the identity class contributes $\Tr(\Phi\mid V^A)$.
\end{lemma}
\begin{proof}
The first assertion is the similarity of twisted operators shown in the proof of Proposition~\ref{prop:trace}. Write $b=b_{\mathfrak c}$, $g=g_{\mathfrak c}$ and $R\coloneqq|C_A(b)|^{-1}\sum_{z\in C_A(b)}z^*$, the projector onto $V^{C_A(b)}$. For $v\in V^{C_A(b)}$ and $z\in C_A(b)$ put $z'=g\sigma(z)g^{-1}\in C_A(b)$. Then
\[
 z^*\Phi g^*v=\Phi\sigma(z)^*g^*v=\Phi(g\sigma(z))^*v=\Phi(z'g)^*v=\Phi g^*z'^*v=\Phi g^*v,
\]
so $\Phi g^*$ preserves $V^{C_A(b)}$. Since $(zg)^*=g^*z^*$, the left side of \eqref{eq:centralizertrace} is $\Tr(\Phi g^*R)$, and $\Phi g^*R$ vanishes on the kernel of $R$ and agrees with $\Phi g^*$ on $V^{C_A(b)}$, which proves \eqref{eq:centralizertrace}.

For the sum, $|[a]|=|A|/|C_\sigma(a)|$ gives
\[
 \sum_{[a]}\Tr(\Phi a^*)=\frac1{|A|}\sum_{a\in A}|C_\sigma(a)|\Tr(\Phi a^*)=\frac1{|A|}\sum_{b\in A}\ \sum_{a:\,a\sigma(b)a^{-1}=b}\Tr(\Phi a^*).
\]
The inner sum is empty unless the class of $b$ is $\sigma$-stable, and for $b=b_{\mathfrak c}$ it runs over the coset $Zg$. Replacing $b$ by $hbh^{-1}$ replaces this coset by its image under $a\mapsto ha\sigma(h)^{-1}$, which preserves traces, so all $|A|/|C_A(b)|$ elements of $\mathfrak c$ contribute equally. The sum is therefore $\sum_{\mathfrak c}|C_A(b)|^{-1}\sum_{z\in C_A(b)}\Tr(\Phi(zg)^*)$, and \eqref{eq:centralizertrace} completes the proof. For the identity class $b=g=1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:reweight}]
For (i), Lemma~\ref{lem:descent} gives $N(X_a)=n_a$ for $\Omega=X(\kb)$ and identifies $C_\sigma(a)$ with the rational automorphisms of the torsor, and Proposition~\ref{prop:reweightsets}(a) gives \eqref{eq:reweight}. By \eqref{eq:mass} the product $\mu([a])|C_\sigma(a)|$ equals one, so weighting mass by $|C_\sigma(a)|$ gives the uniform distribution. For $X=\Spec k$ every $n_a$ is one, and \eqref{eq:reweight} counts the $\sigma$-stable conjugacy classes.

In (ii), \eqref{eq:fibre} is Proposition~\ref{prop:reweightsets}(b). For the identity class $b=g=1$, and the term is $\#(A\backslash X(\kb))^F$, the mass mean by \eqref{eq:orbit}. If $A$ is abelian, every centralizer is $A$, the $\sigma$-stable classes are the $\sigma$-fixed elements, and we may take every $g_{\mathfrak c}=1$. Suppose instead that a central element $c$ has $(H^i)^c=(H^i)^A$ for all $i$, where $H^i=H_c^i(X_{\kb},\Qell)$. Put $b=b_{\mathfrak c}$ and $g=g_{\mathfrak c}$. By Theorem~\ref{th:orbits} for $C_A(b)$ with the bijection $gF$, by Lemma~\ref{lem:descent} and by \eqref{eq:weightedtrace} for the single form $X_{zg}$,
\[
 \#\bigl(C_A(b)\backslash X(\kb)\bigr)^{gF}=\frac1{|C_A(b)|}\sum_{z\in C_A(b)}N(X_{zg})=\sum_i(-1)^i\frac1{|C_A(b)|}\sum_{z\in C_A(b)}\Tr\bigl(\Phi_X(zg)^*\mid H^i\bigr),
\]
which is $\sum_i(-1)^i\Tr(\Phi_Xg^*\mid(H^i)^{C_A(b)})$ by \eqref{eq:centralizertrace}. Since $c\in C_A(b)$, we have $(H^i)^A\subseteq(H^i)^{C_A(b)}\subseteq(H^i)^c=(H^i)^A$, and $g^*$ is the identity on $(H^i)^A$, so the term is the mass mean by \eqref{eq:invariant}. Dividing \eqref{eq:fibre} by the number of terms, which is the number of twisting classes by (i), shows that the uniform mean is the mass mean.

For (iii), every $h\in\mathcal H(k)$ gives an isomorphism $\mathcal Y_v\to\mathcal Y_{hv}$ over $k$, so $N(\mathcal Y_v)$ is constant on $\mathcal H(k)$-orbits. For any function $\phi$ on $\mathcal M(k)$ constant on orbits, the orbit--stabilizer relation gives
\begin{equation}\label{eq:orbitstab}
 \sum_{\mathcal H(k)v}\phi(v)=\frac1{|\mathcal H(k)|}\sum_{v\in\mathcal M(k)}\#\Stab_{\mathcal H(k)}(v)\,\phi(v)=\frac1{|\mathcal H(k)|}\sum_{h\in\mathcal H(k)}\ \sum_{v\in\mathcal M(k),\,hv=v}\phi(v),
\end{equation}
where the first sum runs over the orbits. Taking $\phi=N(\mathcal Y_v)$ and $\phi=1$ gives \eqref{eq:burnsidegeneral}. The correspondence with twisting classes is Theorem~\ref{th:models} for $\mathcal H(\kb)$ acting on the geometric orbit of $v$, with the geometric point sets $\mathcal Y_v(\kb)$, in its algebraic case.

For (iv), apply the first equality in \eqref{eq:orbitstab} to the indicator of $\{v\in\mathcal M^\circ(k):\kappa(v)=C\}$ and to $\phi=1$. For such $v$, the group $\Stab_{\mathcal H(k)}(v)$ consists of the Frobenius-fixed elements of the geometric stabilizer, so it has $\#\Fix(C;\mathcal A)$ elements, which gives \eqref{eq:frobweight}. Under the limiting hypotheses the numerator of \eqref{eq:frobweight} is $\#\mathcal M(k)\bigl(|C|\#\Fix(C;\mathcal A)/|W|+o(1)\bigr)$, and by the same computation the denominator is
\[
 \#\mathcal M(k)\Bigl(\sum_{C'}\frac{|C'|\,\#\Fix(C';\mathcal A)}{|W|}+o(1)\Bigr)=\#\mathcal M(k)\Bigl(\frac1{|W|}\sum_{w\in W}\#\Fix(w;\mathcal A)+o(1)\Bigr),
\]
where $C'$ runs over the conjugacy classes of $W$. Burnside's lemma identifies the last average with $\#(W\backslash\mathcal A)$.
\end{proof}

\section{Independence in families}\label{sec:families}
This section proves the monodromy criterion, Theorem~\ref{th:familyintro}, and constructs families whose mean varies with the parameter although every form occurs exactly once, which proves Theorem~\ref{th:fullintro}.

\subsection{The monodromy criterion}\label{sec:monodromy}
Let $\mathfrak S$ be a smooth geometrically connected $k$-variety, $\mathfrak f:\mathfrak X\to\mathfrak S$ a smooth projective morphism, and $\mathfrak G\to\mathfrak S$ a finite \'etale group scheme acting on $\mathfrak X$ over $\mathfrak S$. By smooth proper base change $R^i\mathfrak f_*\Qellb$ is lisse with fiber $H^i(\mathfrak X_{\bar s},\Qellb)$ at a geometric point $\bar s$. Over a connected finite \'etale Galois cover $\mathfrak S'\to\mathfrak S$ on which $\mathfrak G$ becomes constant with group $A$, the averaging operator $|A|^{-1}\sum_{a\in A}a^*$ on the pullback of $R^i\mathfrak f_*\Qellb$ is invariant under the covering group, which permutes the $a^*$, so it descends to an idempotent endomorphism on $\mathfrak S$. Its image $\mathcal V_i\coloneqq(R^i\mathfrak f_*\Qellb)^{\mathfrak G}$ is a lisse direct summand with fibers $H^i(\mathfrak X_{\bar s},\Qellb)^{\mathfrak G(\bar s)}$. For $s\in\mathfrak S(k_j)$ write $M_j(s)$ for the mass mean over $k_j$ of the twists of $\mathfrak X_s$ by $\mathfrak G_s$ and $\mathrm{Frob}_s$ for the geometric Frobenius at $s$. By \eqref{eq:invariant} over $k_j$,
\begin{equation}\label{eq:familymean}
 M_j(s)=\sum_i(-1)^i\Tr\bigl(\mathrm{Frob}_s\mid(\mathcal V_i)_{\bar s}\bigr).
\end{equation}

\begin{theorem}\label{th:monodromy}
The means $M_j(s)$ are independent of $s\in\mathfrak S(k_j)$ for every $j\ge1$ if and only if the restriction of every $\mathcal V_i$ to $\mathfrak S_{\kb}$ is constant. In that case $M_j(s)=\sum_i(-1)^i\Tr(\mathrm{Frob}_k^j\mid V_i)$, where $V_i$ is the representation of $\Gal(\kb/k)$ through which $\mathcal V_i$ factors and $\mathrm{Frob}_k\in\Gal(\kb/k)$ is geometric Frobenius.
\end{theorem}
\begin{proof}
Each $\mathfrak X_s$ is smooth projective over $k_j$, so by Deligne's theorem \cite[Th\'eor\`eme~1.6]{WeilI} the eigenvalues of $\mathrm{Frob}_s$ on $(\mathcal V_i)_{\bar s}$ are algebraic numbers all of whose complex conjugates have absolute value $q^{ji/2}$. In particular each $\mathcal V_i$ is lisse and pointwise pure of weight $i$.

Suppose the means are independent of the parameter, and let $\mathrm{pr}_1,\mathrm{pr}_2:\mathfrak S\times_k\mathfrak S\to\mathfrak S$ be the projections. The product is smooth and geometrically connected, hence normal and connected. A closed point $z$ of degree $d$ has projections $s_1,s_2\in\mathfrak S(k_d)$, which also lie in $\mathfrak S(k_{dm})$ for every $m\ge1$. Independence over $k_{dm}$ and \eqref{eq:familymean} show that the alternating sums of the $m$-th powers of the eigenvalues of $\mathrm{Frob}_z$ on $(\mathrm{pr}_1^*\mathcal V_i)_{\bar z}$ and on $(\mathrm{pr}_2^*\mathcal V_i)_{\bar z}$ agree for every $m\ge1$. By the Vandermonde argument of Theorem~\ref{th:inc} the two signed multisets of eigenvalues coincide, and because the eigenvalues in degree $i$ have absolute value $q^{di/2}$ under every complex embedding, no eigenvalue of one degree can cancel one of another degree. Hence $\mathrm{Frob}_z$ has the same characteristic polynomial on $\mathrm{pr}_1^*\mathcal V_i$ and $\mathrm{pr}_2^*\mathcal V_i$ for every $i$ and every closed point $z$. The Frobenius elements of closed points are dense in the fundamental group of a normal connected scheme of finite type \cite{Serre}, so by the Brauer--Nesbitt theorem the two pullbacks have isomorphic semisimplifications as representations of $\pi_1(\mathfrak S\times\mathfrak S)$.

Both pullbacks are lisse and pointwise pure on a normal scheme, so their restrictions to $(\mathfrak S\times\mathfrak S)_{\kb}$ are semisimple \cite[Th\'eor\`eme~3.4.1(iii)]{WeilII}. A composition series of an arithmetic representation restricts to a filtration with the same graded pieces, and the restriction of a semisimple representation to the normal subgroup $\pi_1((\mathfrak S\times\mathfrak S)_{\kb})$ is semisimple, because the translates of an irreducible subrepresentation span a stable subspace. Hence the geometric restrictions of $\mathrm{pr}_1^*\mathcal V_i$ and $\mathrm{pr}_2^*\mathcal V_i$ are isomorphic. Restrict this isomorphism along $\mathfrak S_{\kb}\to(\mathfrak S\times\mathfrak S)_{\kb}$, $x\mapsto(x,\bar s)$, for a geometric point $\bar s$. The first pullback becomes $\mathcal V_i|_{\mathfrak S_{\kb}}$ and the second the constant sheaf with fiber $(\mathcal V_i)_{\bar s}$, so $\mathcal V_i$ is geometrically constant.

Conversely, since $\mathfrak S$ is geometrically connected, $\pi_1(\mathfrak S_{\kb})\to\pi_1(\mathfrak S)\to\Gal(\kb/k)\to1$ is exact. If $\pi_1(\mathfrak S_{\kb})$ acts trivially on $\mathcal V_i$, the representation factors through $\Gal(\kb/k)$, the Frobenius of $s\in\mathfrak S(k_j)$ maps to $\mathrm{Frob}_k^j$, and \eqref{eq:familymean} gives the common value.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:familyintro}]
This is Theorem~\ref{th:monodromy}.
\end{proof}

\subsection{Products of elliptic curves}\label{sec:full}
Quadratic twisting by inversion already gives different means on two geometrically isomorphic abelian surfaces, but those twists need not exhaust the forms, because the surfaces may have further automorphisms. The two families constructed in the rest of this section rule this out, because in each the twisting involution generates the full geometric automorphism group in the relevant category. They realize the observation of Santens \cite{Sa} that the invariant cohomology of the twists need not be independent of the variety being twisted. Throughout Sections~\ref{sec:full}--\ref{sec:unmarked} $q$ is odd.

\begin{proposition}\label{prop:product}
Over each finite field of odd characteristic there are two geometrically isomorphic abelian surfaces with different means under quadratic twisting by inversion.
\end{proposition}
\begin{proof}
Let $f$ be a monic irreducible cubic over $k$, for example the minimal polynomial of an element of $k_3\setminus k$, and $E:y^2=f(x)$. Each finite rational $x$ gives zero or two points, so with $O$ the count $N(E)$ is odd and $t\coloneqq q+1-N(E)\ne0$. By Corollary~\ref{cor:quadratic} the quadratic twist $E'$ has $q+1+t$ points. Inversion on a product twists both factors simultaneously, so the geometrically isomorphic products $E\times E$ and $E\times E'$ have means
\[
 \tfrac12\big((q+1-t)^2+(q+1+t)^2\big)=(q+1)^2+t^2,\qquad
 (q+1-t)(q+1+t)=(q+1)^2-t^2.
\]
These labels describe twisting by the specified involution, and to realize all forms we control the full automorphism group.
\end{proof}

\subsection{A common morphism of labels}
Both families use the same pair of square classes at each parameter. Fix a nonsquare $d\in k^\times$. Let $\mathcal U$ consist of the monic squarefree quintics $f$ with $f(-1)\ne0$ for which the six-point set
\[
 B_f\coloneqq\{\infty\}\cup\{x:f(x)=0\}\subset\PP^1(\kb)
\]
has trivial setwise stabilizer in $\PGL_2(\kb)$, and consider the morphism
\begin{equation}\label{eq:index}
 \varrho:\mathcal X=\mathcal U\times\mathbb G_m\longrightarrow
 \mathcal S=\mathcal U\times\AAff^1,\qquad (f,u)\longmapsto(f,u+d/u).
\end{equation}
The labels over $(f,t)$ are the nonzero roots of $z^2-tz+d$. If one root $u$ is rational the other is $d/u$, and since their product is a nonsquare the roots are distinct, in opposite square classes. The parameter $t=1+d$ gives $1,d$ for every $f$.

\begin{lemma}\label{lem:quintic}
The locus $\mathcal U$ is open in $\AAff^5_k$, and $\mathcal U(k)$ contains an irreducible quintic and a quintic whose irreducible factors have degrees $(2,1,1,1)$ or $(4,1)$. If $q>2891$, it also contains a completely split quintic. Thus $\mathcal U,\mathcal X,\mathcal S$ are geometrically integral.
\end{lemma}
\begin{proof}
Work first on the space of ordered distinct finite roots $r_1,\ldots,r_5$ and put $r_6=\infty$. The map to squarefree coefficient space is finite and geometrically surjective, because every root satisfies the monic quintic and inverting the discriminant inverts all differences. For a permutation $\varsigma$ of the six labels, compare the cross-ratios of $(r_1,r_2,r_3,r_j)$ and of their images under $\varsigma$ for $j=4,5,6$. Equality of these three pairs of cross-ratios is equivalent to realizability by a projectivity, since the first three images determine the projectivity uniquely and the cross-ratio is an invertible fractional linear function of its fourth argument. The locus for each $\varsigma$ is therefore closed. By lying-over, the union for $\varsigma\ne1$ has closed image under the finite map, and removing this image and imposing $f(-1)\ne0$ gives $\mathcal U$.

Every projectivity preserving $B_f$ acts faithfully on it, since a projectivity fixing three points is the identity, and its conjugate under Frobenius induces the conjugate permutation by the Frobenius permutation $\tau$ of $B_f$. Let $f$ be a monic irreducible quintic, so that $\tau$ fixes $\infty$ and cycles the roots, and let $\mathcal K$ be the geometric stabilizer, a subgroup of the symmetric group of $B_f$ normalized by $\tau$. We show that $\tau\in\mathcal K$ if $\mathcal K\ne1$. Suppose first that $5\nmid|\mathcal K|$. The stabilizer $\mathcal K_\infty$ is normalized by $\tau$, so $\tau$ permutes its orbits on the five roots transitively, and these orbits have a common size dividing $|\mathcal K_\infty|$ and $5$, hence size one, so $\mathcal K_\infty=1$. The $\mathcal K$-orbit of $\infty$ is $\tau$-stable, so it is $\{\infty\}$, giving $\mathcal K=\mathcal K_\infty=1$, or all of $B_f$, giving $|\mathcal K|=6$. No group of order six has an automorphism of order five, so $\tau$ would centralize $\mathcal K$, which is impossible, since the centralizer of $\tau$ in the symmetric group of $B_f$ is $\langle\tau\rangle$. Suppose next that $5\mid|\mathcal K|$. The Sylow $5$-subgroups of $\mathcal K$ have order five, and their number is $1$ modulo $5$, so conjugation by $\tau$ fixes one of them. Its generator is centralized by $\tau$, because the automorphism group of a cyclic group of order five has order four, so it is a power of $\tau$, and $\tau\in\mathcal K$.

The projectivity $g$ inducing $\tau$ satisfies $F(g)=g$, since both induce $\tau$, and it fixes $\infty$, so $g(x)=cx+e$ with $c,e\in k$, and $g$ sends each root $\alpha$ to $\alpha^q$. If $c\ne1$, then $g$ has a finite rational fixed point $x_0$, the element $c$ is a primitive fifth root of unity, the roots are $x_0+c^i(\alpha-x_0)$, and $f=(x-x_0)^5-(\alpha-x_0)^5$. If $c=1$, then $e\ne0$, the characteristic is five, the roots are $\alpha+ie$, and $f=x^5-e^4x-(\alpha^5-e^4\alpha)$. Thus $f$ lies in a set of at most $q^2$ polynomials of the forms $(x-b)^5-c$ or $x^5-bx-c$ with $b,c\in k$, whereas there are $(q^5-q)/5>q^2$ monic irreducible quintics. An irreducible quintic has $f(-1)\ne0$, so one of them lies in $\mathcal U(k)$.

For $q\ge9$ we construct a quintic of type $(2,1,1,1)$. The stabilizer of a four-point set $\mathcal R$ acts faithfully on it and contains the Klein four-group of double transpositions, which preserve the cross-ratio, and the quotient $S_4/V_4\cong S_3$ acts on the cross-ratio $\varkappa$ through $\varkappa\mapsto1-\varkappa$ and $\varkappa\mapsto1/\varkappa$. Hence $\mathcal R=\{\infty,0,1,\varkappa\}$ has stabilizer exactly $V_4$ unless $\varkappa\in\{-1,2,1/2\}$ or $\varkappa^2-\varkappa+1=0$, and as $q-2>5$ we may choose $\varkappa\in k$ avoiding these values. Each $h\in V_4$ is rational, because Frobenius fixes $\mathcal R$ pointwise and $h$ is determined by its permutation of $\mathcal R$. A nonidentity $h$ stabilizes a conjugate pair $\{x,x^q\}$ with $x\in k_2\setminus k$ only if it fixes both points, which happens for at most one pair, or satisfies $h(x)=x^q$, which by Lemma~\ref{lem:projectivities} has $q+1$ solutions in $\PP^1(\kb)$. So $h$ stabilizes at most $(q+1)/2+1$ such pairs, and since there are $(q^2-q)/2>3\bigl((q+1)/2+1\bigr)$ pairs, we may choose a pair $\mathcal D$ stabilized by no nonidentity element of $V_4$. Now let $\mathcal K$ be the geometric stabilizer of $\mathcal R\cup \mathcal D$, normalized by the Frobenius permutation $\tau$, which is the transposition of $\mathcal D$. If $g\in\mathcal K$ moves $\mathcal D$, then $gF(g)^{-1}\in\mathcal K$ induces the permutation $g\tau g^{-1}\tau^{-1}$. When $g\mathcal D$ meets $\mathcal D$ in one point it is a $3$-cycle fixing three points, which is impossible for a nonidentity projectivity. When $g\mathcal D\subset \mathcal R$ it is a nonidentity element preserving $\mathcal R$ and $\mathcal D$, which contradicts the choice of $\mathcal D$. Thus $\mathcal K$ preserves $\mathcal D$, hence $\mathcal R$, and is trivial. Finally a translation moves a rational point outside $\mathcal R$ to $-1$, and the monic quintic with roots $(\mathcal R\setminus\{\infty\})\cup \mathcal D$, translated, lies in $\mathcal U(k)$.

For $q=3$ and $q=5$ take $f=x(x^4+x^3+x^2+1)$, and for $q=7$ take $f=x(x^4+x^3+1)$. In each case the quartic factor is irreducible over $k$ and $f(-1)\ne0$. A projectivity preserving $B_f$ is determined by the images of $\infty$, $0$ and a root $\alpha$ of the quartic, which are three distinct points of $B_f$, and a direct computation over $k_4$ shows that among the $120$ ordered triples only $(\infty,0,\alpha)$ determines a projectivity preserving $B_f$. So these $f$ lie in $\mathcal U(k)$ and have type $(4,1)$.

For $q>2891$ we bound the degree of a polynomial whose nonvanishing implies membership in $\mathcal U$. For each $\varsigma\ne1$ take a four-element set of labels containing a moved label but not its image, so that it differs from its image. Order it and compare its cross-ratio with the permuted one, in homogeneous coordinates $r_i=(r_i:1)$ for $i\le5$ and $r_6=(1:0)$, using $[a,b;c,e]=\det(a,c)\det(b,e)/(\det(a,e)\det(b,c))$. Every determinant has degree at most one, so clearing denominators gives a polynomial of degree at most four, which is nonzero because a finite label in the symmetric difference occurs on only one side of the equality, where the cross-ratio is nonconstant in that variable. Multiplying one such polynomial for each $\varsigma\ne1$ by $\prod_{i<j\le5}(r_i-r_j)\prod_{i=1}^5(r_i+1)$ gives a nonzero polynomial of degree at most $4(6!-1)+10+5=2891$ whose nonvanishing implies membership in $\mathcal U$. A nonzero polynomial whose degree in each variable is less than $q$ does not vanish on $k^5$, by the univariate root bound applied successively, which gives a completely split quintic in $\mathcal U(k)$. Since $\mathcal U,\mathcal X,\mathcal S$ are nonempty opens of affine spaces, they are geometrically integral.
\end{proof}

\subsection{Curves and polarized Jacobians}
The first family consists of the Jacobians of the double covers branched at $B_f$. Over $\mathcal X$ define $C$ by the two charts
\[
 y^2=u f(x),\qquad w^2=u z^6 f(1/z),\qquad z=1/x,\quad w=yz^3.
\]
Let $O$ denote the section at infinity and $\iota$ the involution changing the sign of $y$. The equations are monic quadratics in the covering coordinates, so the map to $\PP^1_{\mathcal X}$ is finite flat and the family is projective and flat. The finite roots and the root at $z=0$ are simple, and since $2u$ is invertible the family is smooth. The simple zeros also exclude a square in the geometric rational function field, so the fibers are geometrically integral.

\begin{lemma}\label{lem:autcurves}
Each geometric fiber has genus two and full automorphism group $\{1,\iota\}$. Its Jacobian as a principally polarized abelian variety has automorphisms $\{1,[-1]\}$, with $\iota$ inducing $[-1]$.
\end{lemma}
\begin{proof}
At a finite nonbranch point $\mathrm{d}x/y$ is regular and nonvanishing, and at a finite branch point this follows from $2y\,\mathrm{d}y=u f'(x)\,\mathrm{d}x$. At $O$ the differential becomes $-z\,\mathrm{d}z/w$, which has order two because $w$ is a parameter and $z$ has order two. Thus $2O$ is canonical. For a smooth projective integral curve, Riemann--Roch gives $\deg K=2g-2$ and $h^0(K)=g$ \cite[IV, Theorem~1.3 and its corollaries]{Hartshorne}. Hence $g=2$, the differentials $\mathrm{d}x/y,x\,\mathrm{d}x/y$ form a basis, and the canonical map is $x$. Every automorphism therefore acts projectively on the target and preserves $B_f$, so by the choice of $\mathcal U$ it acts trivially there, leaving only the two automorphisms of the quadratic extension.

For smooth complete curves over an algebraically closed field, Torelli's theorem \cite[Theorem~12.1]{MilneJ} identifies their Abel maps under an isomorphism of polarized Jacobians up to a curve isomorphism, a sign and a translation. Apply this to a polarized automorphism, with Abel map $j(P)=[P-O]$. Both possible curve automorphisms fix $O$, so evaluation there shows that the translation is zero. The fibers of $x$ give $P+\iota P\sim 2O$, whence $j(\iota P)=-j(P)$. Since the $j(P)$ generate the geometric degree-zero divisor classes, only $\pm1$ can occur on the Jacobian. Both preserve the polarization, and their differentials are distinct in odd characteristic.
\end{proof}

Take $Y^J\coloneqq\Pic^0_{C/\mathcal X}$ with the canonical principal polarizations. For a projective flat curve with integral fibers the relative Jacobian exists compatibly with base change, and for a smooth such curve it is an abelian scheme \cite[Theorem~8.1 and subsequent discussion]{MilneJ}. The section $O$ identifies the represented functor with degree-zero line bundles modulo pullbacks from the base, and in genus two the theta divisor is the image of $P\mapsto[P-O]$ \cite[\S6]{MilneJ}. Thus the identifications of curves preserving $O$ used below also preserve the polarizations of the Jacobians.

\begin{lemma}\label{lem:twoclasses}
For fixed $f\in\mathcal U(k)$ let $V_u$, $u\in k^\times$, be objects in the category of varieties or of principally polarized abelian varieties. Suppose geometric isomorphisms $\psi_u:(V_u)_{\kb}\to(V_1)_{\kb}$ are given and the full geometric automorphism group of $V_1$ in that category is $\{1,h\}$ with $h\ne1$ defined over $k$. If $F(\psi_u)=\psi_u$ for squares and $F(\psi_u)=h\psi_u$ for nonsquares, the square classes give exactly all forms of $V_1$ over $k$. This applies to $Y^J_{f,u}$ with $h=[-1]$.
\end{lemma}
\begin{proof}
For any form with a geometric identification $\psi$ to $V_1$, put $e(\psi)=F(\psi)\psi^{-1}$. Replacing $\psi$ by $g\psi$ leaves $e(\psi)$ unchanged, since $F(g)=g$ and the group is abelian. If $\psi_1,\psi_2$ have equal values, then $\psi_2^{-1}\psi_1$ is Frobenius-fixed. This comparison map and its inverse are defined over a finite extension, whose Galois group is generated by Frobenius. Invariant morphisms descend by the fpqc sheaf property of representable functors \cite[Descent, \S35.13]{Stacks}, and preservation of the structure can be checked after extension. Conversely, composing an identification with a rational isomorphism leaves the value unchanged. Both values occur by hypothesis, proving the classification. On the curves, the identification $(x,y)\mapsto(x,y/\sqrt u)$ changes by $\iota$ under Frobenius exactly for nonsquares, with the effect on polarized Jacobians given by Lemma~\ref{lem:autcurves}.
\end{proof}

\begin{lemma}\label{lem:parity}
Put $n=N(C_{f,1})$, $n'=N(C_{f,d})$, $\tilde n=N_2(C_{f,1})$, and write $J,J'$ for the two Jacobians. Then $n+n'=2(q+1)$, $\tilde n=N_2(C_{f,d})$ and
\begin{equation}\label{eq:jac}
 N(J)=\frac{n^2+\tilde n}{2}-q,\qquad N(J')=\frac{(n')^2+\tilde n}{2}-q.
\end{equation}
Write $\beta$ for the number of rational points of $B_f$ and $\delta$ for the number of closed points of degree two in $B_f$. Then
\begin{equation}\label{eq:congruences}
 n\equiv\beta\pmod2,\qquad \tilde n\equiv2(q+1)-\beta+2\delta\pmod4.
\end{equation}
The arithmetic mean of $N(J)$ and $N(J')$ is integral, odd if $f$ is irreducible, and even if the irreducible factors of $f$ have degrees $(1,1,1,1,1)$, $(2,1,1,1)$ or $(4,1)$. For every prime $\ell\nmid q$ it equals
\begin{equation}\label{eq:middle}
 1+q^2+\Tr\bigl(\Phi_J\mid H^2_{\mathrm{\acute et}}(J_{\kb},\Qell)\bigr).
\end{equation}
\end{lemma}
\begin{proof}
Above each rational finite $x$ the two fiber sizes add to two, even at the roots. Both curves contain $O$, and they become isomorphic over $k_2$. This proves the first two assertions.

On $C_{f,1}$ the number of rational effective divisors of degree two is
\[
 \frac{n(n+1)}2+\frac{\tilde n-n}2=\frac{n^2+\tilde n}2,
\]
the first term counting pairs of rational points with repetition and the second quadratic closed points. Subtracting $2O$ identifies degree-two line bundle classes with $J(k)$. For such a bundle $L$, Riemann--Roch gives $h^0(L)=1+h^0(K\otimes L^{-1})$, valid over $k$ because global sections commute with field extension. A degree-zero bundle has a nonzero section exactly when trivial, so every class except the canonical class has one effective representative, while the canonical class has $q+1$, one for each line in its two-dimensional section space. Subtracting the excess $q$ and repeating for the second curve gives \eqref{eq:jac}. In particular $N(J)-N(J')=(q+1)(n-n')\equiv0\pmod4$, since both factors are even, so the mean is integral and has the parity of $N(J)$.

A rational point of $\PP^1$ outside $B_f$ has zero or two rational lifts and one in $B_f$ has one, so $n\equiv\beta\pmod2$. Over $k_2$ every rational point outside $B_f$ has two lifts, because every element of $k^\times$ becomes a square, which gives $2(q+1)-\beta$ points above $\PP^1(k)$. The remaining points of $\PP^1(k_2)$ come in conjugate pairs. A pair outside $B_f$ contributes zero or four points, because Frobenius carries the lifts of one point to those of the other, and a pair in $B_f$ contributes two. This proves \eqref{eq:congruences}. For irreducible $f$ we have $(\beta,\delta)=(1,0)$, so $n$ is odd, $n^2\equiv1$ and $\tilde n\equiv-1\pmod4$, and $n^2+\tilde n\equiv0\pmod4$. For the other three types $(\beta,\delta)$ is $(6,0)$, $(4,1)$ or $(2,0)$, so $n$ is even and $n^2+\tilde n\equiv2\pmod4$, as $2(q+1)\equiv0\pmod4$. Subtracting the odd $q$ in \eqref{eq:jac} proves the parities.

For an abelian variety over an algebraically closed field with $\ell$ invertible, $H^1$ is dual to the rational Tate module and $H^i=\bigwedge^i H^1$ \cite[Theorem~15.1]{MilneA}, so inversion acts by $(-1)^i$. Since $J$ is proper, its compactly supported cohomology is ordinary cohomology, and only degrees $0,2,4$ remain in \eqref{eq:invariant}. The determinant of the $q$-power Frobenius isogeny on the Tate module is its degree \cite[Proposition~12.9 and Theorem~19.1 with its proof]{MilneA}, and the dual pullback on $H^1$ has the same determinant. For the function field $K_J$ this degree is $[K_J:K_J^q]=q^2$, as one sees by choosing a transcendence basis $t_1,t_2$: in the two towers over $k(t_1^q,t_2^q)$ the equal degrees $[K_J:k(t_1,t_2)]$ and $[K_J^q:k(t_1^q,t_2^q)]$ cancel, leaving $[k(t_1,t_2):k(t_1^q,t_2^q)]=q^2$. The eigenvalue on $H^4$ is therefore $q^2$, and degree zero contributes one, which proves \eqref{eq:middle}.
\end{proof}

\subsection{Unmarked surfaces}\label{sec:unmarked}
For the second family we impose the simultaneous involution by blowing up four points on a product. The fiber $\Sigma\subset C$ over $x=-1$ is finite \'etale of degree two over $\mathcal X$ because $u f(-1)$ is a unit. In $T=C\times_{\mathcal X}C$ take the disjoint center
\begin{equation}\label{eq:blowup}
 Z\coloneqq\{(P,P):P\in \Sigma\}\sqcup\{(O,P):P\in \Sigma\},\qquad Y^B\coloneqq\Bl_Z(T).
\end{equation}
No marking of the blow-down is retained. The center is smooth of relative codimension two in the smooth family $T$, and \'etale locally we are blowing up the zero section in a relative affine plane. In coordinates $a,b$ the charts are $(a,b/a)$ and $(a/b,b)$ \cite[Lemmas~37.17.1 and 37.17.3 and the intervening model]{Stacks}, exhibiting smoothness and compatibility with fibers. Each geometric point of the center is replaced by a projective line. The blow-up is projective over $T$, and its geometric fibers are integral since the integral complement of the exceptional curves is dense.

\begin{lemma}\label{lem:autblow}
Every geometric fiber $Y^B_{f,u}$ has full automorphism group of order two generated by the lift of $(\iota,\iota)$.
\end{lemma}
\begin{proof}
Over $\kb$ write $C_0$ for the curve, $T_0=C_0^2$, $\widetilde T_0=Y^B_{f,u}$, and $b:\widetilde T_0\to T_0$ for the blow-up. We show that the canonical rational map of $\widetilde T_0$ agrees up to Segre embedding with the morphism
\[
 g_0=(x,x)\circ b:\widetilde T_0\longrightarrow Q=\PP^1\times\PP^1.
\]
Pullback identifies the spaces of regular two-forms on $T_0$ and $\widetilde T_0$. For surjectivity, a regular two-form on $\widetilde T_0$ defines one on $T_0$ away from the four points. To extend it at one of them, take parameters $a,b_0$ from the two factors in the local ring $R$. A local coefficient belongs to $R_a\cap R_{b_0}$ in the fraction field, and this intersection equals $R$. Indeed $(a)$ is prime by smoothness of the factor slice and $b_0\notin(a)$, so in an equality $s/a^i=t/b_0^j$ successive cancellation of $a$ shows that $a^i$ divides $s$. This also proves uniqueness of the extension.

The canonical bundle of $T_0$ is the exterior tensor product of the two canonical bundles, and its sections are spanned by the four products of the basis differentials of Lemma~\ref{lem:autcurves}. To see this, trivialize by $\mathrm{d}x/y$ and evaluate in the first variable at two finite nonbranch points with distinct $x$-coordinates. The evaluation matrix has rows $(1,x(P))$ at these points, and inverting it recovers two global differentials on the second curve as coefficients. The reconstructed section agrees on every slice with second variable fixed, because the two evaluations are jointly injective. This proves the description of the canonical map on the dense open where $b$ is an isomorphism.

An automorphism $g$ of $\widetilde T_0$ acts projectively on the canonical image, the Segre quadric, and by density the induced automorphism $\bar g$ of $Q$ satisfies $g_0g=\bar g g_0$ everywhere. A line on this quadric is a ruling line, since its nonnegative projection degrees sum to one, and disjointness distinguishes the two families. Thus $\bar g$ either preserves the rulings or interchanges them. In the first case it acts by a projectivity on each factor, since each projected map and its inverse are constant along the corresponding fibers and descend to that factor. The second case differs by the swap.

Outside the two images of the center, a geometric fiber of $g_0$ has four distinct points off the branch lines and fewer on them. The closure of the locus of finite fibers of size less than four is therefore
\[
 (B_f\times\PP^1)\cup(\PP^1\times B_f),
\]
and $\bar g$ preserves this union. Both factor projectivities therefore stabilize $B_f$, so both are the identity. The swap does not preserve the locus $\{(-1,-1),(\infty,-1)\}$ of positive-dimensional fibers, hence $\bar g=1$.

Over the function field of $Q$ we adjoin $y_i$ with $y_i^2=u f(x_i)$ for $i=1,2$, and an automorphism over $Q$ must send each $y_i$ to $\pm y_i$. Write $h$ for the corresponding pair of deck transformations of $T_0$, so that $bg=hb$ as morphisms by density. The points with positive-dimensional $b$-fibers are exactly the center, so $h$ preserves it. Unequal signs would take $(P,P)$ to an off-diagonal pair of finite points outside the center, whereas both equal-sign choices preserve the center and lift by functoriality of the blow-up. This proves the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:fullintro}]
Lemma~\ref{lem:quintic} gives the geometric integrality of both spaces in \eqref{eq:index}. Each nonempty rational fiber contains exactly one label of each square class, so Lemma~\ref{lem:twoclasses} proves completeness for the polarized family. For the unmarked surfaces the same scaling of $y$ on both factors preserves the description of the center and therefore induces geometric identifications of the blow-ups, whose nontrivial Frobenius discrepancy is the simultaneous involution of Lemma~\ref{lem:autblow}, defined over $k$. Lemma~\ref{lem:twoclasses} proves completeness in this category as well.

The blow-up at label $u$ has $N(C_{f,u})^2+qN(Z_{f,u})$ rational points, because each rational center point is replaced by $q+1$ points and every rational point maps to a rational point. Exactly one of $f(-1),df(-1)$ is a square, so the center counts at $1,d$ are $4,0$ in some order. In the notation of Lemma~\ref{lem:parity} the mean in the fiber at $t=1+d$ is therefore
\begin{equation}\label{eq:unmarkedmean}
 \frac{n^2+(n')^2}{2}+2q=(q+1)^2+\bigl(n-(q+1)\bigr)^2+2q.
\end{equation}
This integer has the parity of $n$, hence of $\beta$. Take the irreducible quintic and the quintic of type $(2,1,1,1)$ or $(4,1)$ supplied by Lemma~\ref{lem:quintic}, at the same $t=1+d$. For $q>2891$ the completely split quintic, with $\beta=6$, may be used in place of the second. They have $\beta=1$ and $\beta\in\{4,2\}$, so the unmarked means have different parities, and Lemma~\ref{lem:parity} gives different parities for the polarized family, where \eqref{eq:middle} identifies the varying trace. For the unmarked family the full automorphism group was computed directly in Lemma~\ref{lem:autblow}.
\end{proof}
\section{Examples}\label{sec:examples}
This section computes the two means for the examples of Table~\ref{tab:examples}, in order of dimension, and proves the first four parts of Corollary~\ref{cor:four}. Santens \cite{Sa} noted that the invariant part of $H^1$ vanishes for the elliptic curves, and described the group and the variety for $E[2]$ and, tentatively, for the binary cubics. In Corollaries~\ref{cor:torsors}, \ref{cor:cubics}, \ref{cor:quadratic} and~\ref{cor:cube} the prime power $q$ is odd. An elliptic curve over $k$ has a Weierstrass equation with the point at infinity as origin, and a nonsingular Weierstrass cubic with this origin is elliptic \cite[III, \S\S1--2 and Proposition~3.1]{Silverman}. For odd $q$, completing the square, we may write $E:y^2=f(x)$ with $f$ a separable cubic. The unique point at infinity is $O=[0:1:0]$, and inversion sends $(x,y)$ to $(x,-y)$.

\subsection{Dimension zero}\label{sec:dimzero}
\begin{corollary}\label{cor:torsors}
For every elliptic curve $E/k$, write $E[2]^\delta$ for the translation torsor of class $\delta$. Then
\[
 \frac1{|H^1(k,E[2])|}\sum_{\delta\in H^1(k,E[2])}N(E[2]^\delta)=1.
\]
\end{corollary}
\begin{proof}
The fixed scheme of inversion is $E[2]$, which consists of $O$ and the three points $(r,0)$ with $f(r)=0$, all reduced, so it is finite \'etale. The translation action of $A=E[2](\kb)$ on this scheme is transitive, and uniform classes give mass because $A$ is abelian. Directly, $|H^1(k,E[2])|=|A/(F-1)A|=|E[2](k)|$, and the equation $x-F(x)=a$ is solvable precisely in the trivial class, with $|E[2](k)|$ solutions.
\end{proof}

The \'etale algebras over $k$ are the simplest twists by a nonabelian group. We write $\mathrm p(n)$ for the number of partitions of $n$, with $\mathrm p(0)=1$.

\begin{proposition}\label{prop:etale}
Let $n\ge1$. The \'etale $k$-algebras $L$ of degree $n$ satisfy $\sum_L1/|\Aut L|=1$. The mean number of $k$-algebra homomorphisms $L\to k$ is one for the weight $1/|\Aut L|$, and
\[
 \frac{\mathrm p(0)+\mathrm p(1)+\cdots+\mathrm p(n-1)}{\mathrm p(n)}
\]
for uniformly random $L$.
\end{proposition}
\begin{proof}
An \'etale algebra of degree $n$ is the ring of functions of a finite \'etale $k$-scheme of degree $n$, that is, of a set of $n$ geometric points with a Frobenius permutation, as in the proof of Lemma~\ref{lem:descent}. The \'etale algebras are therefore the twists of $k^n$ by the constant group $S_n$ acting on $\Spec k^n$, their twisting classes are the conjugacy classes of $S_n$, and the class of $L$ is the partition $\lambda$ of $n$ given by the degrees of its factor fields. The homomorphisms $L\to k$ are the rational points of $\Spec L$, and they number $m_1(\lambda)$, the number of parts of $\lambda$ equal to one. The automorphism group of $L$ is the centralizer of a permutation of type $\lambda$, so $1/|\Aut L|$ is the mass, whose total is one by Lemma~\ref{lem:descent}. The group $S_n$ is transitive on the $n$ points, so Theorem~\ref{th:headline}(i) gives the mean one. Partitions of $n$ with at least $i$ parts equal to one correspond to partitions of $n-i$, so $\sum_{\lambda\vdash n}m_1(\lambda)=\sum_{i=1}^n\mathrm p(n-i)$, which gives the uniform mean.
\end{proof}

The total mass is the unramified term of Bhargava's mass formula \cite[Theorem~1]{Bhargava}, \cite[Theorem~1.1]{Kedlaya}, which he derives from Serre's mass formula for totally ramified extensions \cite{SerreMass}. For a local field with residue field $k$ it gives the total weight $\sum_{j=0}^{n-1}P(n,n-j)q^{-j}$ to the \'etale algebras of degree $n$, each weighted by the inverse of its number of automorphisms and of $q^c$, $c$ its discriminant exponent, where $P(n,n-j)$ is the number of partitions of $n$ into $n-j$ parts. The algebras with $c=0$ correspond to the \'etale algebras over $k$, and $P(n,n)=1$. Theorem~\ref{th:reweight}(ii) evaluates the uniform sum differently. The centralizer of a permutation of type $\lambda$ has one orbit on $\{1,\dots,n\}$ for each part size of $\lambda$, so $\sum_\lambda m_1(\lambda)$ is also the total number of distinct part sizes of the partitions of $n$.

Binary cubic forms realize the case $n=3$ through equations.

\begin{corollary}\label{cor:cubics}
Let $\mathcal B_\Delta$ be the coefficient vectors of binary cubics $f=aX^3+bX^2Y+cXY^2+dY^3$ of discriminant exactly $\Delta\in k^\times$, and $Z_f\subset\PP^1$ the scheme of distinct projective zeros of $f$. Then
\begin{equation}\label{eq:cubics}
 |\mathcal B_\Delta|=q(q^2-1),\qquad
 \frac1{|\mathcal B_\Delta|}\sum_{f\in\mathcal B_\Delta}N(Z_f)=1.
\end{equation}
\end{corollary}
\begin{proof}
For a row $z=(X,Y)$, $\GL_2$ acts on forms and their projective roots by $(M\cdot f)(z)=\det(M)^{-1}f(zM)$ and $M\cdot[z]=[zM^{-1}]$, compatibly. Over $\kb$ factor $f$ into three linear forms. The discriminant
\[
 b^2c^2-4ac^3-4b^3d-27a^2d^2+18abcd
\]
is the product of the squared pairwise determinants of their coefficient columns, as one checks for $a\ne0$ from $a^4\prod_{i<j}(r_i-r_j)^2$. Substitution multiplies it by $\det(M)^6$ and the scalar contributes $\det(M)^{-4}$, so $\SL_2$ preserves the exact discriminant.

A unique projectivity matches any two ordered triples of distinct points, and since $\lambda I$ acts on forms by $\lambda$, exactly one scalar multiple of a lift matches the forms. Thus the $\GL_2$-stabilizer of a form with distinct roots acts on them as the full $S_3$. For $XY(X-Y)$ the matrix exchanging $X$ and $Y$ fixes the form and has determinant $-1$, so on the stabilizer the determinant is the sign character, which is nontrivial because $q$ is odd. A matrix matching two forms of equal discriminant has determinant $\pm1$, and in the negative case we may multiply it on the right by an odd element of the source stabilizer. Hence $\SL_2$ acts transitively at the geometric level, with stabilizer $A_3$ transitive on the roots. The rational form $Y(X^2-(\Delta/4)Y^2)$ has discriminant $\Delta$, and $|\SL_2(k)|=q(q^2-1)$. Since $\SL_2$ is smooth and connected and the roots form one orbit, Theorem~\ref{th:models} applied to the equivariant incidence $f(z)=0$ gives \eqref{eq:cubics}.

For square $\Delta$, Frobenius fixes the roots of the base form and acts trivially on $A_3$, and the identity and the two $3$-cycles give the split and irreducible types with probabilities $1/3$ and $2/3$. For nonsquare $\Delta$, Frobenius acts on $A_3$ by inversion, so $\sigma-1$ is bijective on $A_3$, there is one class, and every form has one rational root.
\end{proof}

For a fixed discriminant the stabilizer $A_3$ is abelian, and mass and uniform classes agree. Dropping the condition on the discriminant enlarges the stabilizer to $S_3$.

\begin{proposition}\label{prop:allcubics}
Let $\mathcal B$ be the set of binary cubic forms over $k$ of nonzero discriminant, with $\GL_2(k)$ acting by $(M\cdot f)(z)=\det(M)^{-1}f(zM)$. Then $|\mathcal B|=|\GL_2(k)|$, the orbits are the three classes of forms whose zero schemes are split, of degrees $(2,1)$, and irreducible, and the mean number of zeros in $\PP^1(k)$ is one over $\mathcal B$ and $4/3$ over the orbits.
\end{proposition}
\begin{proof}
The first paragraph of the proof of Corollary~\ref{cor:cubics} and the first two sentences of its second paragraph use no restriction on $q$. They show that the forms of nonzero discriminant are those with three distinct projective roots, that $\GL_2(\kb)$ acts transitively on them, and that the stabilizer of such a form acts on its roots as the full group $S_3$, faithfully because a projectivity fixing three points is the identity. The base form $XY(X-Y)$ has rational roots, so Frobenius acts trivially on the stabilizer, the twisting classes are the three conjugacy classes of $S_3$, and the class of a permutation with $e$ fixed points gives zero schemes with $e$ rational points. Theorem~\ref{th:models} gives $|\mathcal B|=|\GL_2(k)|$ and one orbit for each class. Uniform forms induce mass, so their mean is one by Theorem~\ref{th:headline}(ii), and uniform orbits give $(3+1+0)/3$ by Theorem~\ref{th:reweight}(i).
\end{proof}

The comparison inside a fixed square discriminant is the same reweighting. Among the forms of discriminant $\Delta$, the split and irreducible zero schemes have probabilities $1/3$ and $2/3$ by the proof of Corollary~\ref{cor:cubics}, and they have $6$ and $3$ automorphisms over $k$. Weighting by these numbers, as in Theorem~\ref{th:reweight}(i) for the group $S_3$ restricted to its two classes contained in $A_3$, makes the two isomorphism types equally likely and gives the mean $3/2$ instead of one.

Four points on the projective line give a family of twists, since the cross-ratio varies. We write $\mathrm{Div}_4$ for the set of reduced effective divisors of degree four on $\PP^1_k$, on which $\PGL_2(k)$ acts, put $n(D)\coloneqq\#D(k)$, and record the Frobenius class of $D$ as the cycle type of Frobenius on its four geometric points, that is, as the partition of $4$ given by the degrees of its closed points.

\begin{proposition}\label{prop:fourpoints}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The set $\mathrm{Div}_4$ has $q^4-q^2$ elements, and the mean of $n(D)$ over $\mathrm{Div}_4$ is one.
\item There are $2q+1-2[2\mid q]+2[3\mid q-1]+[3\mid q]$ orbits of $\PGL_2(k)$ on $\mathrm{Div}_4$, and the sum of $n(D)$ over a set of representatives is $2q+2-3[2\mid q]+4[3\mid q-1]+2[3\mid q]$.
\item As $q\to\infty$, the Frobenius classes $1^4$, $2^2$, $2\,1^2$, $4$ and $3\,1$ have limiting probabilities $1/24$, $1/8$, $1/4$, $1/4$ and $1/3$ for uniform $D\in\mathrm{Div}_4$, and $1/12$, $1/4$, $1/4$, $1/4$ and $1/6$ for uniform orbits.
\end{enumerate}
\end{proposition}
\begin{proof}
A reduced divisor of degree $r\ge2$ is a squarefree monic polynomial of degree $r$ in an affine coordinate, or of degree $r-1$ together with the point at infinity. There are $q^r-q^{r-1}$ squarefree monic polynomials of degree $r$, so $|\mathrm{Div}_4|=q^4-q^2$, and the divisors containing a given rational point number $q^3-q^2$. The mean of $n(D)$ is therefore $(q+1)(q^3-q^2)/(q^4-q^2)=1$.

For (ii) we evaluate \eqref{eq:burnsidegeneral} with Lemma~\ref{lem:projectivities}, recording for each $h\in\Gamma=\PGL_2(k)$ the pair formed by the number of $h$-fixed divisors and the sum of $n$ over them, divided by $|\Gamma|=q^3-q$, summed over elements of each type. The identity contributes $(q,q)$. A nonidentity $h$ fixes $D$ only if $D$ is a union of fixed points of $h$ and free orbits of its order $l$, so $l\in\{2,3,4\}$. Write $f$ for the number of rational fixed points of $h$. For $l=2$ and odd $q$, $D$ consists of two free orbits that are Frobenius-stable, or of a Frobenius pair of free orbits, or of both fixed points and one stable free orbit. There are $q+1-f$ stable free orbits, half of them of rational points, and $((q^2-1)-(q+1-f))/2$ Frobenius pairs. In the split case $f=2$ this gives $q(q-1)$ fixed divisors with total $q^2-1$, and in the nonsplit case $f=0$ it gives $q(q+1)$ divisors with total $(q+1)^2$. With $q(q+1)/2$ and $q(q-1)/2$ elements, the involutions contribute $(q,q+1)$. For even $q$ the involutions are the $q^2-1$ translations, $D$ consists of two free orbits, and the same count gives $q(q-1)$ divisors with total $q(q-1)$, so the contribution is $(q-1,q-1)$. For $l=3$, $D$ is a rational fixed point and a stable free orbit. A split element of order three has $2(q-1)$ such divisors with total $4(q-1)$, and there are $q(q+1)$ of them when $3\mid q-1$, contributing $(2,4)$. A translation of order three in characteristic three has $q$ divisors with total $2q$, and the $q^2-1$ translations contribute $(1,2)$. Nonsplit elements of order three have no rational fixed point. For $l=4$, $D$ is one stable free orbit, of rational points for one shift in four. Split elements contribute $q(q+1)\cdot(q-1)(1,1)/|\Gamma|=(1,1)$ when $4\mid q-1$, and nonsplit elements contribute $q(q-1)\cdot(q+1)(1,1)/|\Gamma|=(1,1)$ when $4\mid q+1$, so for odd $q$ the elements of order four contribute $(1,1)$ in all. Adding these contributions proves (ii).

For (iii) we apply Theorem~\ref{th:reweight}(iv) with $W=S_4$ acting by conjugation on its Klein four-subgroup $V_4$. The stabilizer of $D$ acts faithfully on its four geometric points and contains $V_4$, since the cross-ratio is invariant under double transpositions. The quotient $S_4/V_4\cong S_3$ acts faithfully on cross-ratios, so the stabilizer is $V_4$ except on the geometric orbits whose cross-ratio is fixed by a nonidentity element of $S_3$, of which there are finitely many. By Theorem~\ref{th:models} the rational divisors in one of these orbits form at most $24$ orbits of $\Gamma$, so the sum of the orders of their stabilizers in $\Gamma$ is at most $24|\Gamma|=O(q^3)$, and they are negligible. Otherwise Frobenius acts on $V_4$ by conjugation by its permutation of the points. The divisors with Frobenius class $\lambda$ number $\prod_d\binom{c_d}{m_d}$ in the notation of \eqref{eq:closedpoints}, which is $q^4/\mathfrak z_\lambda+O(q^3)$ with $\mathfrak z_\lambda\coloneqq\prod_dd^{m_d}m_d!$, where $m_d$ is the number of parts of $\lambda$ equal to $d$, and $1/\mathfrak z_\lambda$ is the proportion of permutations of type $\lambda$. The numbers of elements of $V_4$ fixed by the five classes are $4,4,2,2,1$, and $V_4$ has two orbits under $S_4$, which gives the second list.
\end{proof}

In each geometric orbit with stabilizer $V_4$ both means are one, because $V_4$ is abelian and transitive on the four points, so the excess in (ii) comes from the harmonic and equianharmonic configurations.

\subsection{Curves}\label{sec:curves}
\begin{corollary}\label{cor:quadratic}
For every elliptic curve $E/k$ and its nonsquare quadratic twist $E'$,
\[
 \frac{N(E)+N(E')}{2}=q+1.
\]
\end{corollary}
\begin{proof}
For a nonsquare $d$, the isomorphism from $E$ to $dy^2=f(x)$ over $\kb$ divides $y$ by $\sqrt d$, and Frobenius changes the sign of this square root. The two labels therefore give the two twisting classes of the constant group $\{1,[-1]\}$ with equal probability. The geometric fibers of $x:E\to\PP^1$, with $x(O)=\infty$, are exactly the orbits, so \eqref{eq:orbit} gives the assertion.
\end{proof}

\begin{corollary}\label{cor:cube}
Suppose $\operatorname{char}k>3$. For $b\in k^\times$ put $E^D:y^2=x^3+bD^2$, including its point at infinity. Then
\[
 \frac1{|k^\times/(k^\times)^3|}\sum_{D\in k^\times/(k^\times)^3}N(E^D)=q+1.
\]
\end{corollary}
\begin{proof}
Let $A=\mu_3(\kb)$ act on $E^1$ by scaling $x$, with $\sigma(\zeta)=\zeta^q$. If $\alpha^3=D$, the isomorphism $(x,y)\mapsto(\alpha^2x,Dy)$ to $E^D$ has cocycle value $(F(\alpha)/\alpha)^2$, and replacing $D$ by $Dr^3$ gives the rational coordinate change $(x,y)\mapsto(r^2x,r^3y)$. The homomorphism $k^\times\to A/(\sigma-1)A$, $D\mapsto[F(\alpha)/\alpha]$, is well defined, has the cubes as kernel, and is surjective, since any $\alpha$ with $\alpha^{q-1}=\zeta$ has rational cube. Since squaring permutes this quotient of a group of order three, the cube classes parametrize the $|A^\sigma|=\gcd(3,q-1)$ twisting classes bijectively and give mass. The equation $x^3=y^2-b$ identifies the fibers of $y:E^1\to\PP^1$, including $\{O\}$ at infinity, with the orbits, so \eqref{eq:orbit} applies.
\end{proof}

A smooth conic over $k$ has a rational point, by the argument at the start of the proof of Lemma~\ref{lem:points}, so it is isomorphic to $\PP^1$, has no nontrivial forms, and has $q+1$ points. The next proposition treats all forms of an elliptic or hyperelliptic curve.

\begin{proposition}\label{prop:central}
Let $C$ be an elliptic curve over $k$ or, for odd $q$, a hyperelliptic curve over $k$ of genus at least two, and consider its forms as an elliptic curve or as a curve, respectively. For the uniform distribution on their $k$-isomorphism classes and for the weight $1/|\Aut_k|$, the mean number of rational points is $q+1$. The same holds over all $k$-isomorphism classes of elliptic curves and, for odd $q$, of hyperelliptic curves of a given genus.
\end{proposition}
\begin{proof}
Let $A$ be the geometric automorphism group, fixing the origin in the elliptic case, and let $\iota$ be inversion, or the hyperelliptic involution. Inversion is central because automorphisms fixing the origin are homomorphisms, and $A$ is finite \cite[III, Theorem~10.1]{Silverman}. A hyperelliptic curve has a unique linear system $g^1_2$ \cite[IV, Proposition~5.3]{Hartshorne}, so every automorphism conjugates $\iota$ to itself, $\iota$ is defined over $k$, and $A$ acts on the quotient $C/\iota$ through a group of projectivities preserving the $2g+2\ge6$ branch points, with kernel $\{1,\iota\}$. A projectivity fixing three points is the identity, so $A$ is finite in this case too. The forms are the twists by $A$ \cite[X, Theorem~2.2 and \S5]{Silverman}, and by the remarks after Lemma~\ref{lem:descent} the classes correspond to the forms, with $|C_\sigma(a)|$ automorphisms over $k$. The quotient by $\iota$ is a smooth projective curve of genus zero over $k$, hence $\PP^1$ by the argument for conics, and its geometric fibers are the $\iota$-orbits. By Theorem~\ref{th:headline}(i) over $k_m$, the mass mean of the twists by $\{1,\iota\}$ over $k_m$ is $q^m+1$ for every $m\ge1$. Every automorphism acts trivially on $H^0$ and on $H^2\cong\Qell(-1)$, so \eqref{eq:invariant} over $k_m$ gives $\Tr(\Phi^m\mid(H^1)^\iota)=0$ for all $m$, and the determinant argument in the proof of Theorem~\ref{th:inc} shows that $(H^1)^\iota=0$. Thus $\iota$ and $A$ have the same invariants in every degree, Theorem~\ref{th:reweight}(ii) shows that the uniform mean is the mass mean, and \eqref{eq:invariant} gives $1+q$. The last assertion follows by taking the union over geometric isomorphism classes.
\end{proof}

\subsection{Surfaces}\label{sec:surfaces}
The automorphism groups of quadric surfaces and of del Pezzo surfaces of degree six are infinite, and the following lemma reduces their forms to twists by finite groups.

\begin{lemma}\label{lem:lang}
Let $X$ be a quasi-projective $k$-variety with $\Aut(X_{\kb})=\mathcal H(\kb)\rtimes D$, for a smooth connected algebraic group $\mathcal H$ over $k$ acting faithfully on $X$, and $D$ is a finite subgroup normalized by Frobenius. Then the forms of $X$ correspond to the twisting classes of $D$.
\end{lemma}
\begin{proof}
The forms correspond to $H^1(k,\Aut(X_{\kb}))$ \cite[Theorem~4.5.2]{Poonen}, which, as in the proof of Lemma~\ref{lem:descent}, is the set of twisting classes of $\Aut(X_{\kb})$, because each element lies in a finite Frobenius-stable subgroup $\mathcal H(k_m)D$, for $m$ so large that every element of $D$ and its conjugation action on $\mathcal H$ are defined over $k_m$. Two elements of $D$ that are twisted conjugate by $xd'$ with $x\in\mathcal H(\kb)$ are twisted conjugate by $d'$, as one sees modulo the normal Frobenius-stable subgroup $\mathcal H(\kb)$, so the map from classes of $D$ is injective. For surjectivity let $y\in\mathcal H(\kb)$ and $d\in D$. Conjugation by $d$ is an algebraic automorphism of $\mathcal H_{\kb}$, so $x\mapsto dF(x)d^{-1}$ is the Frobenius of a form of $\mathcal H$, which is smooth and connected. Lang's theorem \cite[Theorem~5.12.19(a)]{Poonen} for this form gives $x\in\mathcal H(\kb)$ with $y=x\,dF(x)^{-1}d^{-1}$, and then $x^{-1}(yd)F(x)=d$.
\end{proof}

\begin{proposition}\label{prop:quadric}
Every smooth quadric surface over $k$ is isomorphic to $\PP^1\times\PP^1$, with $(q+1)^2$ points, or to its twist by the exchange of the factors, with $q^2+1$ points. Both means over these two classes are $q^2+q+1=N(\PP^2)$.
\end{proposition}
\begin{proof}
Over $\kb$ the proof of Lemma~\ref{lem:points} splits off two hyperbolic planes, so a smooth quadric surface is $\PP^1\times\PP^1$ in its Segre embedding. An automorphism permutes the two rulings. If it preserves both, it maps the fibers of each projection to fibers and so acts on each factor. Hence $\Aut((\PP^1\times\PP^1)_{\kb})=(\PGL_2\times\PGL_2)(\kb)\rtimes\{1,\xi\}$ with $\xi$ the exchange, and Lemma~\ref{lem:lang} gives two forms. The twist by $\xi$ has the points $(x,y)$ with $y=F(x)$ and $x=F(y)$, which correspond to $\PP^1(k_2)$. The map $((a:b),(c:d))\mapsto(ac:ad+bc:bd)$ to $\PP^2$ is Frobenius-equivariant and its geometric fibers are the orbits of $\xi$, so Theorem~\ref{th:headline}(i) gives the mass mean $N(\PP^2)$, which is also the uniform mean since the group is abelian.
\end{proof}

In degrees one and two the Geiser and Bertini involutions play the part of the central involution of Proposition~\ref{prop:central}. For a del Pezzo surface $S$ over $k$ we use that $N(S)=q^2+1+q\,a(S)$, where $a(S)$ is the trace of Frobenius on $\Pic(S_{\kb})$ \cite[Theorem~27.1]{Manin}, \cite[(2.1)]{BFL}. Let $\Phi$ be pullback on $\Pic(S_{\kb})$ by the base change of the Frobenius morphism of $S$, the inverse of the Galois action of Frobenius, which has the same trace because it has finite order and integral trace. For a twist $S_a$ the corresponding operator is $\Phi a^*$, by the identity $\pi_{X_t}\phi_t=\phi_ta_t\pi_X$ in the proof of Proposition~\ref{prop:trace}, and these operators satisfy the relations of Lemma~\ref{lem:tracefibre}.

\begin{proposition}\label{prop:dp21}
Let $S$ be a del Pezzo surface of degree two or one over $k$. For the uniform distribution on the $k$-isomorphism classes of forms of $S$ and for the weight $1/|\Aut_k|$, the mean of $N$ is $q^2+q+1$. The same holds over all $k$-isomorphism classes of del Pezzo surfaces of degree two, and of degree one.
\end{proposition}
\begin{proof}
The group $A=\Aut(S_{\kb})$ acts faithfully on the finite set of $(-1)$-curves \cite[Lemma~2.5]{Zaitsev}, so it is finite, and the forms of $S$ correspond to its twisting classes as in Proposition~\ref{prop:central}. The anticanonical morphism in degree two, and the bianticanonical morphism in degree one, is a separable finite morphism $\varpi$ of degree two onto $\PP^2$ or onto $\PP(1,1,2)$ \cite[\S\S4.1 and~5.1]{BFL}, and we write $\gamma$ for its nontrivial deck involution, the Geiser or Bertini involution. Every automorphism preserves $K_S$, hence commutes with $\varpi$ up to an automorphism of the target, and so conjugates $\gamma$ to a nontrivial deck transformation of $\varpi$, which is $\gamma$. Thus $\gamma$ is central, and for the same reason it is fixed by Frobenius. For $D\in\Pic(S_{\kb})$ the class $D+\gamma^*D=\varpi^*\varpi_*D$ is a rational multiple of $K_S$, because the divisor class group of the target has rank one. If $D\cdot K_S=0$, then $(D+\gamma^*D)\cdot K_S=0$ and $K_S^2\ne0$ give $\gamma^*D=-D$. Hence the invariants of $\gamma$ in $V=\Pic(S_{\kb})\otimes\mathbb Q$ are $\mathbb QK_S=V^A$. By Lemma~\ref{lem:tracefibre} the sum of $a(S_a)$ over the twisting classes is the sum over $\mathfrak c$ of $\Tr(\Phi g_{\mathfrak c}^*\mid V^{C_A(b_{\mathfrak c})})$. Each centralizer contains $\gamma$, so each term is the trace on $\mathbb QK_S$, which is one. The uniform mean of $a$ is therefore one, and so is the mass mean $\Tr(\Phi\mid V^A)$. The last assertion follows by taking the union over geometric isomorphism classes.
\end{proof}

In degrees five and six all surfaces are geometrically isomorphic, and the Frobenius of the twist by $a$ acts on the twisting group by conjugation by $a$.

\begin{proposition}\label{prop:dp5}
Let $S_0$ be the blow-up of $\PP^2_k$ in the four points $(1:0:0)$, $(0:1:0)$, $(0:0:1)$ and $(1:1:1)$. Every del Pezzo surface of degree five over $k$ is a form of $S_0$, and the forms correspond to the seven conjugacy classes of $\Aut(S_{0,\kb})\cong S_5$, each of which occurs. The form $S_a$ for the class of $a$ has $q^2+1+q\,\operatorname{fix}(a)$ points, where $\operatorname{fix}(a)$ is the number of fixed points of $a$ on five letters. The mean of $N$ is $q^2+q+1$ for the weight $1/|\Aut_k|$ and $q^2+1+12q/7$ for uniform classes.
\end{proposition}
\begin{proof}
Over $\kb$ a del Pezzo surface of degree five is the blow-up of $\PP^2$ in four points in general position \cite[Theorem~24.4]{Manin}, and a projectivity moves them to the four given points. The group $A=\Aut(S_{0,\kb})$ is isomorphic to $S_5$, by the case of trivial type of \cite[Theorem~1.5]{Zaitsev}, and acts faithfully on the ten $(-1)$-curves \cite[Lemma~2.5]{Zaitsev}. These curves, the four exceptional curves and the transforms of the six lines through two of the points, are defined over $k$, so Frobenius commutes with every element of $A$ on them, and $\sigma$ is the identity. By Lemma~\ref{lem:descent} the forms correspond to the seven conjugacy classes of $S_5$.

The projectivities permuting the four points form a subgroup $S_4$ of $A$ acting on $\Pic(S_{0,\kb})$, with basis the line class and the four exceptional classes, by permuting the exceptional classes. Since $S_5$ has no outer automorphisms, every subgroup of index five is the stabilizer of a letter. The orthogonal complement of $K_{S_0}$ in $V=\Pic(S_{0,\kb})\otimes\mathbb Q$ is therefore a representation of $S_5$ of dimension four whose restriction to $S_4$ is the permutation representation on four letters. Among the representations of $S_5$ of dimension four, only the standard representation has this restriction, because a sum of characters of degree one restricts to such a sum, and the standard representation twisted by the sign restricts to a representation containing the sign character. Hence $K_{S_0}^\perp$ is the standard representation, which is the reflection representation of $W(A_4)\cong S_5$, $V$ is the permutation representation on five letters, and the trace of $a^*$ on $V$ is $\operatorname{fix}(a^{-1})=\operatorname{fix}(a)$, and the point count follows from $N(S_a)=q^2+1+q\,a(S_a)$ with $\Phi$ trivial. The mass mean of $f$ is one, as $S_5$ is transitive, and the seven classes have $5+3+2+1+1+0+0=12$ fixed points in total.
\end{proof}

\begin{proposition}\label{prop:dp6}
Let $S_0$ be the blow-up of $\PP^2_k$ in the three coordinate points, and let $D_{12}\subset\Aut(S_0)$ be the group generated by the permutations of the coordinates and the lift $\upsilon$ of the quadratic transformation $(x:y:z)\mapsto(yz:xz:xy)$. Every del Pezzo surface of degree six over $k$ is a form of $S_0$, and the forms correspond to the six conjugacy classes of $D_{12}\cong S_3\times\mathbb Z/2$. The form $S_a$ has $q^2+1+q\Tr(a^*\mid\Pic(S_{0,\kb}))$ points, and this trace takes the values $4,1,2$ on the identity, the $3$-cycles and the transpositions, and $2,-1,0$ on their products with $\upsilon$. Under the mass distribution on the twisting classes of $D_{12}$ the mean of $N$ is $q^2+q+1$, and under uniform classes it is $q^2+1+4q/3$.
\end{proposition}
\begin{proof}
Over $\kb$ a del Pezzo surface of degree six is the blow-up of three noncollinear points \cite[Theorem~24.4]{Manin}, which a projectivity moves to the coordinate points. The quadratic transformation lifts to an automorphism $\upsilon$ of $S_0$ exchanging the exceptional curve over each point with the transform of the line through the other two \cite[V, Example~4.2.3]{Hartshorne}. It commutes with the permutations, so $D_{12}\cong S_3\times\mathbb Z/2$, and $D_{12}$ acts on the hexagon formed by the six $(-1)$-curves as its full symmetry group. The kernel of the action of $\Aut(S_{0,\kb})$ on the hexagon preserves the three exceptional curves, so it descends to the projectivities fixing the coordinate points and preserving the coordinate lines, which form the diagonal torus $T$. Hence $\Aut(S_{0,\kb})=T(\kb)\rtimes D_{12}$. All of these automorphisms are defined over $k$, so Lemma~\ref{lem:lang} identifies the forms with the six conjugacy classes of $D_{12}$. In the basis $L,E_1,E_2,E_3$ of $\Pic(S_{0,\kb})$ the permutations fix $L$ and permute the $E_i$, while $\upsilon^*L=2L-E_1-E_2-E_3$ and $\upsilon^*E_i=L-E_j-E_l$ for $\{i,j,l\}=\{1,2,3\}$. The traces of $a^*$ are therefore as stated, and they do not change under $a\mapsto a^{-1}$. The classes have $1,2,3,1,2,3$ elements, so the mass mean of the trace is $(4+2+6+2-2+0)/12=1$, and the uniform mean is $(4+1+2+2-1+0)/6=4/3$.
\end{proof}

Zaitsev shows that a del Pezzo surface of degree five or six over a finite field with a prescribed image of Galois in the automorphism group of its graph of $(-1)$-curves exists exactly when that image is cyclic \cite[Corollary~1.4 and Theorem~1.7]{Zaitsev}, in accordance with Propositions~\ref{prop:dp5} and~\ref{prop:dp6}. Smooth cubic surfaces have no nontrivial automorphisms in general, and the mean over all smooth cubic equations is $q^2+q+1$ for every $q$ by the counts of Das discussed in Section~\ref{sec:global}. For the quadratic twists of an abelian surface the twisting group is abelian and the two means agree, but they depend on the surface by Proposition~\ref{prop:product}.

\section{The twisting group and orbit space of a quartic del Pezzo surface}\label{sec:pencils}
This section applies the orbit and model formulas to quartic del Pezzo surfaces, which gives the mean $P=q^2+q+1$ for random equations in odd characteristic, and then sets up the models and automorphisms in every characteristic on which Sections~\ref{sec:forms} and~\ref{sec:global} rest. A quartic del Pezzo surface $S$ over $k$ is a smooth projective geometrically integral surface whose anticanonical divisor $-K_S$ is ample of self-intersection four. By a pencil we mean a two-dimensional subspace of quadratic forms in five variables, with its projective line of members. Santens \cite{Sa} proposed the automorphism group scheme of the surface as the twisting group and observed that it can be noncommutative. This group contains the abelian group of sign changes in a simultaneous eigenbasis of the pencil, the flips of Lemma~\ref{lem:flips}, and in odd characteristic the geometric orbit space of this subgroup is the plane. He also noted that Swaminathan's computations suggest that only a copy of $\Qell(-1)$ in $H^2$ matters.

These surfaces over finite fields have been studied from several directions. Their weighted counts with each Frobenius class are determined by the $S_5$-equivariant point counts of the moduli space of these surfaces with an identification of the geometric Picard lattice, which is $M_{0,5}$, computed by Bergvall and Gounelas \cite[Table~1]{BG}, and Bergvall records the counting questions for quartic surfaces as solved \cite[\S1.1]{Bergvall}. Over a field of characteristic not two with at least five elements, Skorobogatov shows that the twist containing a rational line is determined by the projective class of the singular divisor \cite[Theorem~2.3]{Sk}. Flynn \cite[Theorem~2]{Flynn} realizes every such surface over a field of characteristic not two as a twist attached to a homogeneous space for $2$-descent on the Jacobian of a genus-two curve. Rybakov \cite{Rybakov} constructed these surfaces with prescribed zeta functions, and Trepalin \cite[Theorem~1.4]{Trepalin} determined which Frobenius classes occur over each finite field. Our description of the forms in Section~\ref{sec:forms} is a version of this classical picture, and the new results concern the statistics of the two sampling rules.

\begin{proposition}\label{prop:fixedpencil}
Assume that $q$ is odd, and let $S\subset\PP^4_k$ be a smooth complete intersection of two quadrics. For the projective coordinate sign changes in a simultaneous geometric eigenbasis, uniform torsor classes give mean $P$. Uniform ordered pairs of quadratic forms with smooth complete intersection surface also give mean $P$, even after fixing any occurring zero divisor of the binary determinant of the pencil, and so do uniform pencils with smooth base surface.
\end{proposition}
\begin{proof}
Represent the quadrics by symmetric matrices, and over $\kb$ take a singular member $B$ and an independent member $C$. Every nonzero $v\in\ker B$ satisfies $v^tCv\ne0$, since otherwise $[v]$ would be a base point at which one defining differential vanishes. If $\dim\ker B\ge2$, the restriction of $C$ to a projective line in the kernel would have a geometric zero, so the kernel is one-dimensional. In a basis ending in a generator $v$, the coefficient of $t$ in $\det(B+tC)$ is the determinant of the invertible complementary block times $v^tCv$, which is nonzero. Hence the binary determinant has five simple projective roots, which form a reduced divisor $T$ of degree five.

Some rational member is nonsingular. For $q\ge5$ there are more than five rational members, and for $q=3$ a reduced rational divisor of degree five containing all four rational points would require a fifth. So the pencil has a rational basis $B,C$ with $B$ nonsingular. The operator $L=B^{-1}C$ is self-adjoint for $B$ and has five distinct eigenvalues $\lambda_i$. Its eigenlines are pairwise orthogonal, so all diagonal entries $b_i$ of $B$ in the eigenbasis are nonzero. Frobenius permutes the eigenlines, so independent sign changes on them give a compatible group action, with the common sign acting trivially in projective space. The forms
\[
 Q_j(x)\coloneqq x^tBL^jx=\sum_i\lambda_i^j b_i x_i^2,\qquad 0\le j\le4,
\]
are rational over $k$, and the Vandermonde matrix expresses them as an invertible linear change of the five weighted squares $b_ix_i^2$. On $Q_0=Q_1=0$ the remaining three forms have no common projective zero. Inverting the linear change and taking square roots shows that the map $[Q_2:Q_3:Q_4]$ is geometrically onto $\PP^2$, and after a common scaling proportional squares give exactly one sign orbit, even when some coordinates vanish. Because the group is abelian, Theorem~\ref{th:headline}(i) gives the first mean.

Now fix an occurring determinant divisor for ordered pairs. The same rational basis change serves for all pairs at this level, and their eigenvalues agree as sets. Ordering the lines accordingly and rescaling over $\kb$ to make all $b_i=1$ shows that the level is one geometric $\GL_5$-orbit. Its stabilizer preserves $B$ and commutes with $L$, so it consists precisely of the independent signs. The action $B\mapsto M^{-t}BM^{-1}$, and likewise on $C$, transports surface points by $M$, and $\GL_5$ is smooth and connected, so Theorem~\ref{th:models} applies and the common scalar sign does not change the point orbits. Hence every level has mean $P$, and combining the levels gives the unconditional mean. Since each pencil has $|\GL_2(k)|$ ordered bases, the same mean holds for pencils.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:four}]
Corollaries~\ref{cor:torsors}--\ref{cor:cube} give the first four means and Proposition~\ref{prop:fixedpencil} the fifth.
\end{proof}

\subsection{Models in every characteristic}
The remaining results on quartic del Pezzo surfaces hold over every finite field.

\begin{lemma}\label{lem:geometry}
Every quartic del Pezzo surface over $k$ is anticanonically a smooth intersection of two quadrics in $\PP^4$, uniquely up to projective coordinates, and conversely. Mark the pencil by identifying its parameter line with $\PP^1$. The singular members form a reduced divisor $T$ of degree five, and each is a cone, with point vertex off the surface, over a smooth quadric surface. Every reduced $k$-divisor of degree five occurs for a marked model containing a $k$-line, and two geometric marked models with the same divisor are isomorphic respecting the marking.
\end{lemma}
\begin{proof}
By Bernasconi and Tanaka \cite[Theorem~2.15(4), arXiv numbering]{BT}, a geometrically canonical del Pezzo surface of degree four with $H^0(\mathcal O_S)=k$ has the stated complete intersection model, and smoothness and proper geometric integrality give these hypotheses. Conversely, for a smooth complete intersection the conormal bundle is $\mathcal O_S(-2)^2$ and the ambient canonical bundle is $\mathcal O(-5)$. Taking determinants in the conormal sequence gives $-K_S=\mathcal O_S(1)$, of self-intersection $2\cdot2=4$. The resolution
\[
 0\longrightarrow\mathcal O(-4)\longrightarrow\mathcal O(-2)^2
 \longrightarrow\mathcal I_S\longrightarrow0
\]
and the vanishing of intermediate cohomology of line bundles on $\PP^4$ \cite[III, Theorem~5.1]{Hartshorne} give, for $j=0,1,2$,
\[
 H^1(\mathcal I_S(j))=0,\qquad
 \bigl(h^0(\mathcal I_S),h^0(\mathcal I_S(1)),h^0(\mathcal I_S(2))\bigr)=(0,0,2).
\]
Since these equalities also hold over $\kb$, $S$ is geometrically connected, the hyperplane system is complete, and the quadrics through $S$ form precisely the given pencil. Being smooth and geometrically connected, $S$ is geometrically integral. Since the embedding is by the complete anticanonical system, every isomorphism extends uniquely to a projectivity carrying one pencil to the other. By the Jacobian criterion no vertex lies on the base.

In odd characteristic the geometric kernel argument of Proposition~\ref{prop:fixedpencil} uses no restriction on $q$. Each singular member has corank one and nonzero determinant derivative in every independent pencil direction, so the five roots are simple and the quotient by each kernel is a nonsingular quadratic space of dimension four. For geometric uniqueness take a nonsingular geometric member $Q_0$ and an independent $Q_1$. In the parameter $Q_1-tQ_0$ the roots $t_i$ are the distinct eigenvalues of the self-adjoint ratio operator, and orthogonality and rescaling give
\[
 Q_0=\sum_i x_i^2,\qquad Q_1=\sum_i t_i x_i^2.
\]
Choosing the same parameter coordinates for two marked models with the given divisor identifies their equations.

To construct a rational model in odd characteristic, choose a rational infinity outside $T$, which exists as in Proposition~\ref{prop:fixedpencil}. In this affine coordinate write $T=V(f)$ with $f$ monic separable of degree five, and on $\Lambda=k[t]/(f)$ put
\begin{equation}\label{eq:tracepair}
 Q_j(x)=\Tr_{\Lambda/k}\bigl(t^jx^2/f'(t)\bigr),\qquad j=0,1.
\end{equation}
Over $\kb$, evaluation at the five roots gives the diagonal pair above after rescaling. A dependence of gradients at a common zero would force support on a single coordinate, incompatible with $Q_0=0$ projectively. To find a line, compare the degree-four coefficients in Lagrange interpolation of $X^i$ at the roots of $f$. For $0\le i\le3$ this gives $\Tr_{\Lambda/k}(t^i/f'(t))=0$, and expanding $t^j(u+vt)^2$ for $j=0,1$ shows that the line $x=u+vt$ lies on both forms.

In characteristic two we use the normal form of Dolgachev and Duncan \cite[Theorems~1.1 and 1.3]{DD} over the algebraically closed field, which applies to a pair in odd dimension $2m+1$ with smooth codimension-two base. For $m=2$ we may take the form with zero $r$-invariant,
\begin{equation}\label{eq:char2}
 Q_0=\sum_{i=0}^2 a_{2i}x_i^2+x_1y_0+x_2y_1,\qquad
 Q_1=\sum_{i=0}^2 a_{2i+1}x_i^2+x_0y_0+x_1y_1.
\end{equation}
The cross-term matrix of $sQ_0+tQ_1$ has rank two at each parameter, so its polar form has radical spanned by $v=(s^2,st,t^2,0,0)$. The member is singular exactly when
\[
 \Delta(s,t)=(sQ_0+tQ_1)(v)=\sum_{i=0}^5a_i s^{5-i}t^i=0,
\]
in which case its form descends to a nonsingular four-dimensional quotient. The two partial derivatives of $\Delta$ are $Q_0(v)$ and $Q_1(v)$, because the terms from differentiating $v$ vanish by the radical condition. A repeated root, or an identically zero polynomial, would give a common zero at which the gradients are dependent. The singular members therefore form a reduced divisor, defined over $k$ by Frobenius stability.

Conversely, insert the coefficients of any reduced binary quintic over $k$ into \eqref{eq:char2}. The two forms are independent by their cross terms and have geometric projective common zeros by dimension. At such a zero any dependence of gradients would put the point in the corresponding radical with both partial derivatives of $\Delta$ zero, so the base is smooth of codimension two. It contains the line $x_0=x_1=x_2=0$. Finally, replacing every $x_i$ by $cx_i$ and dividing both forms by $c$ multiplies all $a_i$ by $c$, so proportional quintics give equivalent marked normal forms, including when there is a root at infinity.
\end{proof}

\subsection{Rulings and the automorphisms fixing the pencil}
We describe the automorphisms in every characteristic through the two rulings on each smooth geometric quadric surface. Splitting off two hyperbolic planes identifies the surface with the projective locus of rank-one $2\times2$ matrices. A line of rank-one tensors fixes one factor, since two generators with both pairs of factors independent would have a sum of rank two. The two choices of fixed factor give the rulings, and distinct lines meet exactly when they belong to opposite rulings.

\begin{lemma}\label{lem:flips}
The geometric automorphisms of a marked surface inducing the identity on its pencil act faithfully on the five pairs of rulings of the quotient quadrics. Their image is the group of even flips
\begin{equation}\label{eq:flip}
 A=\left\{(a_r)_{r\in T(\kb)}\in\{\pm1\}^5:\prod_r a_r=1\right\},
\end{equation}
with Frobenius permuting the indices.
\end{lemma}
\begin{proof}
We first count the automorphisms inducing the identity on the parameter line. A linear lift must preserve the two forms up to a common scalar, since its action on their span induces the identity projectivity. In odd characteristic the lift commutes with the simple-spectrum ratio operator, so it is diagonal in the eigenbasis with diagonal entries of equal squares. Modulo scalars there are $2^5/2=16$ choices. In characteristic two, rescaling by the square root of the inverse multiplier gives a unique lift preserving the forms exactly, and over an algebraically closed field of characteristic two the linear automorphism group of a regular pair with smooth codimension-two base in $\PP^{2m}$ has order $2^{2m}$ \cite[Theorem~1.6 and pp.~101--102]{DD}, so we again obtain $16$ elements.

To describe their action on rulings we construct symmetries. For a singular member $Q_r$ choose a vertex vector $v_r$ and an independent member $Q$, and put $B_Q(x,y)\coloneqq Q(x+y)-Q(x)-Q(y)$. As the vertex is off the base, $Q(v_r)\ne0$. The map
\begin{equation}\label{eq:symmetry}
 x\longmapsto x-\frac{B_Q(x,v_r)}{Q(v_r)}v_r
\end{equation}
preserves $Q$ by expansion and $Q_r$ because $v_r$ is a singular vector for that form. It is an involution and acts trivially on the quotient at $r$. Replacing $Q$ by any independent member leaves the ratio in \eqref{eq:symmetry} unchanged, since both numerator and denominator vanish for $Q_r$.

For $j\ne r$ take $Q=Q_j$. On the quotient at $j$ we obtain the same symmetry in the nonisotropic image $w$ of $v_r$. Let $U_0$ be a totally isotropic two-plane in this four-space. Nonsingularity of the polar form gives $U_0^\perp=U_0$, and as $w\notin U_0$ the functional $B_Q(-,w)$ is nonzero on $U_0$. Its kernel there is exactly the intersection of $U_0$ with its image under the symmetry, because a vector of $U_0$ stays in $U_0$ only if its displacement along $w$ is zero. The two projective lines are therefore distinct and meet, so they belong to opposite rulings.

Each of the five symmetries exchanges the rulings at the other four roots, and the product of any two exchanges just the corresponding pair. These products generate all even sign changes, a group of order $16$, and comparison with the order already computed proves faithfulness and equality. Since the pairs of rulings are intrinsic, Frobenius permutes the signs by its permutation of the roots.
\end{proof}
\section{Forms, Frobenius classes and the bias of uniform classes}\label{sec:forms}
We classify the forms by the action of Frobenius on the rulings at each closed point of the singular divisor, identify this action with the Frobenius class, and compare uniform classes with the inverse-automorphism weighting. A marked class is a $k$-isomorphism class of surfaces together with a marking of the pencil, as in Lemma~\ref{lem:geometry}, and an unmarked class is an ordinary $k$-isomorphism class of surfaces. For a reduced degree-five divisor $T$ over $k$ put
\[
 C(T)\coloneqq\{\text{closed points of }T\},\qquad R(T)\coloneqq T(k),\qquad
 m_T\coloneqq|C(T)|,\qquad H_T\coloneqq\Stab_{\PGL_2(k)}T,
\]
and write $d_i$ for the degree of $i\in C(T)$. For $i\in C(T)$ let $\epsilon_i=+1$ if Frobenius over its residue field preserves the two rulings of the corresponding quotient surface individually, and $\epsilon_i=-1$ if it exchanges them. Write $[T]_k$ for the rational projective orbit of $T$, and call the classes above one such orbit a rational divisor stratum.

\begin{lemma}\label{lem:signs}
For fixed $T$ the marked $k$-classes correspond bijectively to
\begin{equation}\label{eq:patterns}
 E_T\coloneqq\left\{\epsilon\in\{\pm1\}^{C(T)}:\prod_{i\in C(T)}\epsilon_i=1\right\}.
\end{equation}
The unmarked classes over $[T]_k$ correspond to $E_T/H_T$, with $H_T$ permuting closed points. The surface $S_\epsilon$ with pattern $\epsilon$ satisfies
\begin{equation}\label{eq:autos}
 |\Aut_k S_\epsilon|=2^{m_T-1}|(H_T)_\epsilon|.
\end{equation}
For a fixed geometric family one takes the disjoint union over all rational projective orbits contained in the geometric projective orbit of divisors.
\end{lemma}
\begin{proof}
Take as reference surface the marked model with a $k$-line from Lemma~\ref{lem:geometry}. The line avoids the vertices, so its projection to each quotient is a line defined over the residue field of that root, and all signs are positive. At each geometric root we label first the ruling of this line, and Frobenius respects these choices.

Geometric uniqueness and Lemma~\ref{lem:flips} identify the transported Frobenius of any marked form with $aF$ for some $a\in A$. Changing the identification by $u\in A$ replaces $a$ by $uaF(u)^{-1}$, and two actions correspond to isomorphic marked forms precisely when so related. The comparison is then a Frobenius-fixed projectivity, and normalizing a nonzero matrix entry to one shows that it is defined over $k$. Every coefficient $a$ occurs. Lift $a$ to a matrix $M$ preserving both reference forms exactly, which is possible by the proof of Lemma~\ref{lem:flips}. By Lang's theorem for $\GL_5$ \cite[Theorem~5.12.19(a)]{Poonen} there is $g\in\GL_5(\kb)$ with $F(g)=gM$. The pair $Q_j\circ g^{-1}$ is then fixed by Frobenius, because $Q_j\circ M^{-1}=Q_j$, so it is a rational pair, and $g$ identifies it with the reference with transported Frobenius $aF$.

Iterating $aF$ on the ruling labels shows that the sign at a closed point $i$ is the product of the $a_r$ over its Frobenius orbit, so the signs have product one. Conversely, every such pattern arises by putting the prescribed sign on one entry per orbit and setting all others positive. For injectivity suppose that all orbit products are positive. We can then solve $a=u/F(u)$ recursively on each orbit in the full sign group, since the product condition is exactly the consistency condition on returning to the first entry. If necessary we multiply $u$ by the common minus sign, which preserves the ratio and, because there are five entries, makes $u$ even. Applying the argument to the quotient of two vectors with equal orbit products proves injectivity on classes.

Rational marked automorphisms commute with $aF$, so, as $A$ is abelian, they form $A^F$. Signs constant on Frobenius orbits satisfy one nontrivial parity condition, as at least one orbit has odd size, which leaves $2^{m_T-1}$ choices. Changing the marking by $H_T$ permutes the intrinsic signs. A projectivity in $H_T$ lifts to a rational automorphism exactly when the new marked model is marked-isomorphic to the original, that is, when it fixes the pattern. The kernel and image just computed give \eqref{eq:autos} and the orbit description.

Every rational pencil admits a rational marking by choice of basis. Over $\kb$ we may change the parameter by any geometric projectivity, so Lemma~\ref{lem:geometry} identifies geometric isomorphism with geometric projective equivalence of divisors. A geometric orbit can contain several rational projective orbits, whence the disjoint union in the statement.
\end{proof}

\subsection{The Frobenius class}
The signs and degrees determine the Frobenius class. A signed permutation of a set $I$ of five elements is a permutation $w$ of $\{\pm e_r:r\in I\}$ with $w(-e_r)=-w(e_r)$. For each cycle of the underlying permutation, of length $d$ and through $r$, the image of $e_r$ after $d$ steps is $\pm e_r$, and this sign does not depend on $r$ in the cycle. The multiset of pairs of cycle lengths and signs is the signed cycle type of $w$. The even signed permutations, those with an even number of entries $-e$ among the $w(e_r)$, form the Weyl group $W(D_5)$ of the root system $\{\pm e_r\pm e_s:r\ne s\}$. We say that $S_\epsilon$ has \emph{Frobenius type} $\{(d_i,\epsilon_i):i\in C(T)\}$.

\begin{lemma}\label{lem:frobclass}
Let $S=S_\epsilon$ be a quartic del Pezzo surface with singular divisor $T$. The geometric Picard group has exactly ten classes $D$ with $D^2=0$ and $-K_S\cdot D=2$, namely the classes of the two conic bundles cut out by the planes in each singular member through its vertex, one for each ruling. For $r\in T(\kb)$ let $D_r,D_r'$ be the two classes at $r$, with $D_r$ given by the ruling of the reference line, and put $\theta_r\coloneqq D_r-D_r'$. Then $D_r+D_r'=-K_S$, the $\theta_r$ are pairwise orthogonal of square $-4$ and span the orthogonal complement of $K_S$ in $\Pic(S_{\kb})\otimes\mathbb Q$, and the roots of this complement are the classes $(\pm \theta_r\pm \theta_s)/2$ with $r\ne s$. Frobenius acts on the $e_r\coloneqq \theta_r/2$ as an even signed permutation of signed cycle type equal to the Frobenius type of $S$, and
\begin{equation}\label{eq:trace}
 a(S)=1+\sum_{i\in R(T)}\epsilon_i.
\end{equation}
\end{lemma}
\begin{proof}
Over $\kb$, $S$ is the blow-up of $\PP^2$ in five points in general position \cite[Theorem~24.4]{Manin}, so $\Pic(S_{\kb})$ has basis the pullback $\mathcal L$ of a line and the exceptional classes $\mathcal E_1,\dots,\mathcal E_5$, with $-K_S=3\mathcal L-\sum_i\mathcal E_i$. A class $D=w\mathcal L-\sum_ib_i\mathcal E_i$ with $D^2=0$ and $-K_S\cdot D=2$ satisfies $\sum b_i^2=w^2$ and $\sum b_i=3w-2$, and the Cauchy--Schwarz inequality $(3w-2)^2\le5w^2$ forces $w\in\{1,2\}$. The solutions are $\mathcal L-\mathcal E_i$ and $2\mathcal L-\sum_{j\ne i}\mathcal E_j$, ten classes forming five pairs with sum $-K_S$.

Let $Q_r$ be a singular member with vertex $v_r$. A plane of one ruling of $Q_r$ through $v_r$ meets the other quadrics of the pencil in a conic on $S$, and these conics are the fibers of the projection from $v_r$ to the quotient quadric followed by the ruling. Two planes of opposite rulings span a hyperplane meeting $S$ in two such conics, so the two classes $D_r,D_r'$ at $r$ have $D_r^2=D_r'^2=0$, degree two and sum $-K_S$, and they are distinct because distinct fibers of one bundle are disjoint while the two conics meet. The pairs for distinct $r\ne s$ are distinct, because the symmetry \eqref{eq:symmetry} at $r$ preserves the rulings at $r$ and exchanges those at $s$, so it fixes $D_r$ and $D_r'$ and exchanges $D_s$ and $D_s'$. The five pairs at the roots are therefore the five pairs above. In the blow-up basis the differences are $\pm(\mathcal L+\mathcal E_i-\sum_{j\ne i}\mathcal E_j)$, which are pairwise orthogonal of square $-4$, so they span the complement of $K_S$, and $(\theta_i-\theta_j)/2=\pm(\mathcal E_i-\mathcal E_j)$ and $(\theta_i+\theta_j)/2=\pm(\mathcal L-\sum_{l\ne i,j}\mathcal E_l)$ run through the roots, the classes of square $-2$ orthogonal to $K_S$.

Frobenius is defined over the pencil, so it carries the singular member at $r$ to that at $F(r)$ and a ruling to a ruling, hence $D_r$ to $D_{F(r)}$ or $D_{F(r)}'$ and $e_r$ to $\pm e_{F(r)}$. Along the cycle through a geometric point of $i\in C(T)$, after $d_i$ steps the class $D_r$ returns to itself exactly when Frobenius over the residue field of $i$ preserves the rulings at $r$, that is, when $\epsilon_i=1$. The product of all signs is one by \eqref{eq:patterns}, so the signed permutation is even. Its trace on $\Pic(S_{\kb})\otimes\mathbb Q=\mathbb QK_S\oplus\bigoplus_r\mathbb Qe_r$ is one from $K_S$ plus the signs of the fixed coordinates, which are the rational points of $T$, and this is \eqref{eq:trace}.
\end{proof}

\begin{lemma}\label{lem:points}
Write $b(\epsilon)\coloneqq\sum_{i\in R(T)}\epsilon_i$. Then
\begin{equation}\label{eq:surface}
 N(S_\epsilon)=P+q b(\epsilon).
\end{equation}
The inverse-automorphism mean over $[T]_k$ is $P$, and so are the means over pencils and over their ordered bases with divisor in $[T]_k$.
\end{lemma}
\begin{proof}
We count the rational points of a pencil member by splitting off a hyperbolic plane. First, a smooth projective quadric in $n\ge3$ variables has a rational point. For its form $Q$, sum $1-Q^{q-1}$ over all affine vectors. Every monomial has some exponent less than $q-1$, since $2(q-1)<n(q-1)$, and summation in that variable gives zero in $k$. The resulting sum counts zeros in $k$ and vanishes, so the origin cannot be the only zero.

By smoothness a nonzero isotropic vector has a polar partner with pairing one, and subtracting from the partner its quadratic value times the isotropic vector makes both vectors isotropic. In the resulting coordinates $xy+Q'(z)$ the projective count is $q^{n-2}+1+q\#V(Q')(k)$, with $q^{n-2}$ points with $x=1$, one vertex at $x=0$, and $q$ points per residual projective zero. For a smooth conic the residual form is unary with no projective zero, so the conic has $q+1$ points. For a smooth quadric in five variables the residual quadric is a smooth conic, and the count is $q^3+1+q(q+1)=N(\PP^3)$. In four variables the two geometric zeros of the residual binary form correspond to the lines through the chosen point, one in each ruling. Of these lines $1+\epsilon$ are rational, where $\epsilon$ is the ruling sign, so the quadric surface has $q^2+1+q(1+\epsilon)$ points, and the cone over it has $N(\PP^3)+q^2\epsilon$.

We count incidences of rational points of $\PP^4$ with rational members of the pencil. Every base point lies on all $q+1$ members, and any other point lies on exactly one member, since the vanishing condition is a nonzero linear equation on the parameter. Comparing with the count by members gives
\begin{equation}\label{eq:pencilinc}
 N(\PP^4)+qN(S_\epsilon)=(q+1)N(\PP^3)+q^2 b(\epsilon),
\end{equation}
which simplifies to \eqref{eq:surface}. By \eqref{eq:autos}, the inverse-automorphism weight of an unmarked class is proportional to the size of its sign orbit, so we may average uniformly over $E_T$. Since the divisor is reduced of degree five, each rational coordinate has another closed point, and reversing these two signs pairs patterns with opposite values at the rational coordinate, so every summand in $b$ has mean zero.

By Lemma~\ref{lem:geometry}, the pencils in $\Gr(2,H^0(\PP^4,\mathcal O(2)))$ representing a given class form a single rational projective orbit with stabilizer $\Aut_k S$, of multiplicity $|\PGL_5(k)|/|\Aut_k S|$, and choosing an ordered basis multiplies it by $|\GL_2(k)|$. Both model means therefore agree with the inverse-automorphism mean on each rational divisor stratum.
\end{proof}

Consequently the distribution of $S$ under uniform pencils is the inverse-automorphism distribution on classes, and summing \eqref{eq:autos} over the classes of a stratum shows that it is obtained by choosing a reduced rational degree-five divisor $T$ uniformly and then $\epsilon\in E_T$ uniformly.

\begin{corollary}\label{cor:zetalines}
Let $S=S_\epsilon$ have singular divisor $T$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item The zeta function of $S$ is
\begin{equation}\label{eq:zeta}
 Z(S,z)^{-1}=(1-z)(1-qz)(1-q^2z)\prod_{i\in C(T)}\bigl(1-\epsilon_i(qz)^{d_i}\bigr).
\end{equation}
\item The number of rational lines on $S$ is $2^{m_T-1}$ if every $\epsilon_i$ is $+1$, and zero otherwise. Its mean over $E_T$, and hence its inverse-automorphism mean on every rational divisor stratum, is one.
\item Under uniform pencils, $N(S)$ has variance $q^2$.
\end{enumerate}
\end{corollary}
\begin{proof}
Over $k_j$ the divisor $T$ has rational points only above the closed points $i$ with $d_i\mid j$, each contributing $d_i$ points, and Frobenius over $k_j$ at such a point acts on the rulings by $\epsilon_i^{j/d_i}$. Lemma~\ref{lem:points} over $k_j$ therefore gives
\[
 N_j(S)=1+q^{2j}+q^j\Bigl(1+\sum_{d_i\mid j}d_i\epsilon_i^{j/d_i}\Bigr),
\]
and since $\sum_{j}\sum_{d_i\mid j}d_i\epsilon_i^{j/d_i}(qz)^j/j=-\log\bigl(1-\epsilon_i(qz)^{d_i}\bigr)$, exponentiation gives \eqref{eq:zeta}.

Over $\kb$ the surface contains exactly sixteen lines \cite[Theorem~26.2]{Manin}. A line avoids the vertices, so it projects to a line of one ruling in each quotient quadric, and a flip fixing it preserves every such ruling and is trivial by Lemma~\ref{lem:flips}. The sixteen flips therefore act simply transitively on the lines, as also noted by Skorobogatov \cite[\S2.2]{Sk}. In the identification of Lemma~\ref{lem:signs} the reference line $\ell_0$ is rational and the Frobenius of $S_\epsilon$ is $aF$, which sends $h\ell_0$ to $aF(h)\ell_0$. The line $h\ell_0$ is rational exactly when $a=hF(h)^{-1}$, which is possible only when $a$ lies in the class of $1$, that is, when all signs are positive, and then the solutions form a coset of $A^F$, of order $2^{m_T-1}$. Since $|E_T|=2^{m_T-1}$, the mean over $E_T$ is one.

For (iii), by the remark after Lemma~\ref{lem:points} we may take $T$ uniform among the reduced rational divisors of degree five and $\epsilon$ uniform in $E_T$. For distinct $i,j\in R(T)$ the closed points $i,j$ do not exhaust $C(T)$, so the map $\epsilon\mapsto(\epsilon_i,\epsilon_j)$ is onto $\{\pm1\}^2$ with fibers of equal size, and $\epsilon_i\epsilon_j$ has mean zero. Hence $b(\epsilon)$ has conditional mean zero and conditional variance $|R(T)|$. The reduced degree-five divisors number $q^5-q^3$, and those containing a given rational point correspond to the squarefree monic quartics in an affine coordinate, which number $q^4-q^3$. The mean of $|R(T)|$ is therefore $(q+1)(q^4-q^3)/(q^5-q^3)=1$, and \eqref{eq:surface} gives variance $q^2$.
\end{proof}

The degrees $d_i$ and signs $\epsilon_i$ determine the zeta function, but distinct Frobenius types can share it. The types $\{(1,1)^3,(1,-1)^2\}$ and $\{(2,1)^2,(1,1)\}$ both give $(1-qz)^3(1+qz)^2$ in the product, and $\{(2,-1),(1,-1),(1,1)^2\}$ and $\{(4,1),(1,1)\}$ both give $(1-qz)^2(1+qz)(1+q^2z^2)$, so the eighteen types give sixteen zeta functions.

\subsection{Equality for a geometric family}
Uniform classes give equal weights to orbits of sign patterns, regardless of orbit size. To compute this mean we need the cycles of $h\in H_T$ on the \emph{closed points} $C(T)$, rather than on the five geometric roots, and we write $c(h,T)$ for their number. If there is exactly one odd-length cycle and its members are rational, let $u(h,T)$ be its length, and otherwise put $u(h,T)=0$. Define
\begin{equation}\label{eq:strata}
 N_T\coloneqq\frac1{|H_T|}\sum_{h\in H_T}2^{c(h,T)-1},\qquad
 B_T\coloneqq\frac1{|H_T|}\sum_{h\in H_T}2^{c(h,T)-1}u(h,T).
\end{equation}

\begin{lemma}\label{lem:bias}
In any nonempty collection of rational divisor strata, including a full geometric family, the mean with weight one per unmarked $k$-class is
\begin{equation}\label{eq:localbias}
 P+q\frac{\sum_{[T]_k}B_T}{\sum_{[T]_k}N_T}.
\end{equation}
It equals $P$ exactly when every $u(h,T)$ in the collection vanishes. Strict inequality occurs in some geometric family precisely for $q>2$.
\end{lemma}
\begin{proof}
For a statistic $w$ constant on $H_T$-orbits, the sum over sign orbits is
\[
 \frac1{|H_T|}\sum_{h\in H_T}\sum_{\epsilon\in E_T^h}w(\epsilon),
\]
because each sign pattern occurs with its stabilizer multiplicity. An $h$-fixed pattern is constant on every cycle, and only odd-length cycles enter the product constraint in \eqref{eq:patterns}. At least one exists, since the sum of the cycle lengths times the degrees of their closed points is five. Hence there are $2^{c(h,T)-1}$ fixed patterns.

The sign of an even cycle is free, and the sign of an odd cycle can be reversed together with that of any other odd cycle. A nonzero average sign can therefore occur only on a unique odd cycle, whose sign must then be positive. Degrees are constant on cycles, so this cycle contributes to $b$ precisely when its members are rational, and the fixed-pattern average of $b$ is $u(h,T)$. Taking $w=1$ and $w=b$ gives $N_T$ and $B_T$ as the respective sums over unmarked classes above $[T]_k$, and \eqref{eq:surface} proves \eqref{eq:localbias}. Since every summand in $B_T$ is nonnegative, equality holds exactly as asserted. In particular a trivial geometric projective stabilizer suffices for equality. The identity alone cannot force a rational sign, since a single closed point of degree five is nonrational.

For odd $q\ge5$ take $T=\{0,\pm a,\pm b\}$ with $a,b$ nonzero and $a\ne\pm b$, and put $h(t)=-t$. For $q=3$ use the same $h$ and the roots of $t(t^2+t+2)(t^2-t+2)$, whose two quadratic factors have nonsquare discriminant $2$ and are exchanged by $h$. For even $q\ge4$ take infinity and two distinct affine pairs under $h(t)=t+1$. In each case the unique odd cycle on closed points is a rational singleton, and nonnegativity gives a positive correction for the entire geometric family and for the global mean.

For $q=2$ the projective line has three rational points and one quadratic closed point, so the possible degree partitions are $5$, $4+1$, $3+2$, $3+1+1$ and $2+1+1+1$. Whenever a rational point occurs, some higher degree occurs exactly once, and that point is a nonrational singleton cycle for every $h\in H_T$. Thus $u$ always vanishes.
\end{proof}
\section{Exact counts and the two Frobenius distributions}\label{sec:global}
We count the isomorphism classes with each Frobenius type by Burnside's lemma, and deduce the global class mean and the two limiting distributions. Let $\Gamma=\PGL_2(k)$, as in Section~\ref{sec:examples}, act on pairs $(T,\epsilon)$ with $T$ a reduced rational divisor of degree five and $\epsilon\in E_T$. By Lemma~\ref{lem:signs} the orbits are the unmarked classes. Applying the stabilizer count of Lemma~\ref{lem:bias} to these pairs, with statistics $1$ and $b$, gives
\begin{equation}\label{eq:burnside}
 \sum_{[T]_k}(N_T,B_T)=\frac1{|\Gamma|}\sum_{h\in \Gamma}\ \sum_{T:\,hT=T}
 2^{c(h,T)-1}\bigl(1,u(h,T)\bigr).
\end{equation}
The order of $\Gamma$ is $q(q^2-1)$, since it acts simply transitively on ordered triples of distinct rational points. We group the terms on the right by the order and fixed points of $h$.

\begin{lemma}\label{lem:projectivities}
For $l>1$ the proportions in $\Gamma$ of elements of order $l$ of unipotent, split semisimple and nonsplit semisimple type are respectively
\begin{equation}\label{eq:proportions}
 \frac{[l=\operatorname{char} k]}q,\qquad
 \frac{\varphi(l)[l\mid q-1]}{2(q-1)},\qquad
 \frac{\varphi(l)[l\mid q+1]}{2(q+1)},
\end{equation}
where $\varphi$ is Euler's totient. For $h$ of order $l$ write $f_j$ for the number of its geometric fixed points rational over $k_j$. Every nonfixed geometric orbit of $h$ has length $l$, and exactly $q^j+1-f_j$ such orbits are stable under $F^j$. For each $i\bmod l$, exactly $(q+1-f_1)/l$ of them have $F=h^i$ on the orbit.
\end{lemma}
\begin{proof}
By Jordan form a nonidentity projectivity over $\kb$ is either a translation or, in eigen-coordinates, multiplication by a primitive $l$-th root of unity. A translation has order the characteristic and one rational fixed point. In the semisimple case the two fixed points are the eigenlines, rational in the split case and conjugate quadratic points in the nonsplit case. In both normal forms all nonfixed orbits have length $l$.

For a prescribed rational fixed point there are $q-1$ nonidentity translations, as one sees by sending that point to infinity. For an unordered pair of rational points or a conjugate quadratic pair, the pointwise stabilizer is cyclic of order $q-1$ or $q+1$, respectively. Indeed, in coordinates taking the pair to zero and infinity, the rational multipliers satisfy $z^q=z$ or $z^q=z^{-1}$ according as Frobenius preserves or exchanges the points. There are $q(q+1)/2$ rational pairs and $q(q-1)/2$ conjugate pairs, and every nonidentity semisimple element determines its pair uniquely. A cyclic stabilizer contains $\varphi(l)$ elements of order $l$ if $l$ divides its order and none otherwise. Dividing the counts by $|\Gamma|$ gives \eqref{eq:proportions}.

Call an orbit of length $l$ free. The equation $F^jx=h^ix$ has exactly $q^j+1$ solutions on the geometric projective line, because the homogeneous cross product has degree $q^j+1$ and the coincidences are simple, the two differentials being respectively zero and invertible. Of these solutions $f_j$ are fixed by $h$. On a free orbit stable under $F^j$, $F^j$ commutes with $h$ and is therefore a single shift $h^i$. Conversely, a solution on a free orbit determines that shift on the whole orbit. Dividing by $l$ gives $(q^j+1-f_j)/l$ free orbits per shift, summing over $i$ gives the total, and $j=1$ gives the last assertion.
\end{proof}

Write $c_r$ for the number of closed points of degree $r$ on $\PP^1$. Such a point contributes $r$ geometric points to the count over $k_j$ exactly when $r\mid j$, so $\sum_{r\mid j}r c_r=q^j+1$, whence
\begin{equation}\label{eq:closedpoints}
 (c_1,c_2,c_3,c_4,c_5)=\left(q+1,\frac{q^2-q}{2},\frac{q^3-q}{3},
 \frac{q^4-q^2}{4},\frac{q^5-q}{5}\right).
\end{equation}

\begin{lemma}\label{lem:global}
The pair on the left of \eqref{eq:burnside} is $(\mathcal N_q,B_q)$ of \eqref{eq:global}.
\end{lemma}
\begin{proof}
For the identity the second component vanishes, since every closed point is a singleton cycle and a reduced degree-five divisor supported on one closed point has no rational point. Each of the seven partitions of five specifies the degrees of the closed points in the divisor. Since the identity has one cycle per closed point, a partition with $s$ parts has coefficient $2^{s-1}$. The normalized first component for the identity is therefore
\begin{equation}\label{eq:idcount}
 \frac{16\binom{c_1}5+8\binom{c_1}3 c_2+4c_1\binom{c_2}2+4\binom{c_1}2 c_3+2c_2c_3+2c_1c_4+c_5}{q(q^2-1)}
 =q(3q-1),
\end{equation}
where the equality follows by substitution and expansion.

A nonidentity $h$ fixes at most two geometric points, so an invariant degree-five divisor contains a free orbit, and in particular $2\le l\le5$. Each Frobenius orbit of free $h$-orbits gives exactly one $h$-cycle on closed points, because the union is transitive under $\langle F,h\rangle$ and passage to closed points takes the quotient by $F$. On a single stable free orbit with shift $h^i$, the resulting cycle has length the index $\gcd(l,i)$ of the shift subgroup, and its closed points have degree $l/\gcd(l,i)$.

For order two the divisor consists of one rational fixed point and two free orbits, so nonsplit elements contribute nothing. Put $f=2$ in the split case and $f=1$ in the unipotent case, and write $n=q+1-f$. By Lemma~\ref{lem:projectivities} there are $n$ stable free orbits, half of each shift. Subtracting the $F$-stable count from the $F^2$-stable count and dividing by two shows that there are $(q^2-q)/2$ Frobenius pairs of free orbits. For each element the first component before normalization is
\[
 f\left(4\binom n2+2\frac{q^2-q}{2}\right),
\]
since two stable free orbits give three cycles including the fixed point, while a Frobenius pair gives two. For positive $u$ the fixed point must be the only odd cycle. If the two free orbits are stable, both must consist of rational points, and these are precisely the orbits of shift zero, of which there are $n/2$. If instead the free orbits form a Frobenius pair, they must give two quadratic closed points exchanged by $h$ rather than one point of degree four. To count such pairs, remove from $\PP^1(k_2)$ the $f$ fixed points and the $2n$ points of all stable free orbits, which are rational over $k_2$ because the shifts have order at most two. Each remaining pair accounts for four points, so there are $(q^2+1-f-2n)/4$ eligible pairs. We obtain the second component
\[
 f\left(4\binom{n/2}2+2\frac{q^2+1-f-2n}{4}\right).
\]
By \eqref{eq:proportions} the element proportion is $1/(2n)$ for odd $q$ and $1/n$ for even $q$, and multiplying and simplifying gives $(3q-4+[2\mid q],q-2)$.

For order three the divisor contains both geometric fixed points and one stable free orbit, so unipotents have too few fixed points. In the split case the two rational singleton cycles force $u=0$, and there are $q-1$ stable free orbits with four patterns each. In the nonsplit case the fixed points form one quadratic closed point, a nonrational singleton cycle, so again $u=0$, and there are $q+1$ stable free orbits with two patterns each. The proportions in \eqref{eq:proportions} give first component $4[3\mid q-1]+2[3\mid q+1]$.

For order four only the split elements have the required rational fixed point. There are two choices of this point and $q-1$ stable free orbits, with two patterns per configuration. Exactly half the shifts have $\gcd(4,i)$ even, and for these the only odd cycle is the rational fixed point, so $u=1$, while otherwise $u=0$. The normalized contribution is $(4,2)[4\mid q-1]$.

For order five the divisor is a single stable free orbit, with one pattern. For the identity shift it consists of five rational points in one cycle, so $u=5$, and for every other shift it is a single point of degree five, so $u=0$. The shifts are equinumerous, so both components per element equal $q+1-f_1$. In the split, nonsplit and unipotent cases $f_1=2,0,1$, respectively, and the three proportions give $(D_q,D_q)$. Adding these four contributions to the identity term \eqref{eq:idcount} gives exactly \eqref{eq:global}.
\end{proof}

\subsection{Counts for each Frobenius type}
We record a Frobenius type $\{(d_i,\epsilon_i)\}$ by the monomial $\prod_d x_d^{\alpha_d}y_d^{\beta_d}$ in variables $x_1,\dots,x_5,y_1,\dots,y_5$, where $\alpha_d$ and $\beta_d$ count the closed points of degree $d$ with sign $+1$ and $-1$. Put $p_{d,l}\coloneqq x_d^l+y_d^l$, and let $\Pi^+$ be the projection onto the span of the monomials of even total degree in the $y_d$. For a partition $\lambda$ of five, $m_d$ is its number of parts equal to $d$ and $\mathfrak z_\lambda=\prod_dd^{m_d}m_d!$, as in the proof of Proposition~\ref{prop:fourpoints}. Put $n\coloneqq q-1+[2\mid q]$ and
\begin{align*}
 \mathcal I_1&\coloneqq\frac{1}{q^3-q}\sum_{\lambda\vdash5}\prod_{d=1}^5\binom{c_d}{m_d}p_{d,1}^{m_d},\\
 \mathcal I_2&\coloneqq p_{1,1}\Bigl(\frac{n-2}{8}\bigl(p_{1,2}^2+p_{2,1}^2\bigr)+\frac n4p_{1,2}p_{2,1}
   +\frac{q-1-[2\mid q]}{4}p_{2,2}+\frac{q+1-[2\mid q]}{4}p_{4,1}\Bigr),\\
 \mathcal I_3&\coloneqq\frac13\bigl([3\mid q-1]p_{1,1}^2+[3\mid q+1]p_{2,1}\bigr)\bigl(p_{1,3}+2p_{3,1}\bigr),\\
 \mathcal I_4&\coloneqq\frac{[4\mid q-1]}2\,p_{1,1}\bigl(p_{1,4}+p_{2,2}+2p_{4,1}\bigr),\qquad
 \mathcal I_5\coloneqq\frac{D_q}5\bigl(p_{1,5}+4p_{5,1}\bigr).
\end{align*}

\begin{proposition}\label{prop:exact}
For every $q$, the number of unmarked $k$-classes of quartic del Pezzo surfaces with a given Frobenius type is the coefficient of its monomial in $\Pi^+(\mathcal I_1+\cdots+\mathcal I_5)$. Their total inverse-automorphism weight is the coefficient in $\Pi^+(\mathcal I_1)$ divided by $2^{m-1}$, where $m$ is the number of closed points, namely
\begin{equation}\label{eq:typeweight}
 \frac{1}{2^{m-1}(q^3-q)}\prod_{d=1}^5\binom{c_d}{m_d}\binom{m_d}{\beta_d},
\end{equation}
and the total inverse-automorphism weight of all classes is $q^2$.
\end{proposition}
\begin{proof}
The Frobenius type is invariant under $\Gamma$, so by Burnside's lemma the number of classes of a given type is $|\Gamma|^{-1}\sum_h$ of the number of $h$-fixed pairs $(T,\epsilon)$ of that type. As in Lemma~\ref{lem:bias}, an $h$-fixed pattern is constant on each cycle of $h$ on $C(T)$, and a cycle of length $l$ through closed points of degree $d$ with sign $\pm1$ contributes $l$ closed points of degree $d$ with that sign, hence the factor $x_d^l$ or $y_d^l$. The product condition in \eqref{eq:patterns} says that the number of negative closed points is even, so the $h$-fixed patterns on $T$ are recorded by $\Pi^+\prod p_{d,l}$, the product running over the cycles. It remains to show that $|\Gamma|^{-1}\sum_h\sum_{hT=T}\prod p_{d,l}$ is $\mathcal I_1+\cdots+\mathcal I_5$, where $\mathcal I_l$ is the contribution of the elements of order $l$. We use the configurations in the proof of Lemma~\ref{lem:global} and record the length and degree of each cycle.

For the identity every closed point is a cycle of length one, which gives $\mathcal I_1$. For order two the rational fixed point gives $p_{1,1}$. A stable free orbit of shift zero consists of two rational points exchanged by $h$, giving $p_{1,2}$, and one of shift one is a quadratic point fixed by $h$, giving $p_{2,1}$, and there are $n/2$ of each with $n=q+1-f$ as there. A Frobenius pair of free orbits gives either two quadratic points exchanged by $h$, which gives $p_{2,2}$ and occurs $(q^2+1-f-2n)/4$ times, or a point of degree four, which gives $p_{4,1}$ and accounts for the remaining Frobenius pairs. The product of $f$ with the proportion of the corresponding elements is $1/n$, and
\[
 \frac1n\binom{n/2}2=\frac{n-2}8,\qquad
 \frac1n\Bigl(\frac n2\Bigr)^2=\frac n4,\qquad
 \frac{q^2+1-f-2n}{4n}=\frac{q-1-[2\mid q]}{4},
\]
and the remaining Frobenius pairs give $(q^2-q)/(2n)-(q-1-[2\mid q])/4=(q+1-[2\mid q])/4$, which gives $\mathcal I_2$. For order three the fixed points are two rational points, giving $p_{1,1}^2$, or one quadratic point, giving $p_{2,1}$. By \eqref{eq:proportions} the proportion times the number of stable free orbits is $[3\mid q-1]$ and $[3\mid q+1]$ in the two cases, and a third of these orbits have shift zero, giving three rational points in one cycle and $p_{1,3}$, while the others give a cubic point fixed by $h$ and $p_{3,1}$. This is $\mathcal I_3$. For order four, two choices of rational fixed point, the proportion $[4\mid q-1]/(q-1)$ and $(q-1)/4$ stable free orbits of each shift give $\mathcal I_4$, since shift zero gives $p_{1,4}$, shift two gives two quadratic points exchanged by $h$ and $p_{2,2}$, and the other two shifts give a point of degree four. For order five the divisor is one stable free orbit, of shift zero with probability $1/5$, giving $p_{1,5}$, and otherwise a point of degree five, and the proportions give $\mathcal I_5$.

By \eqref{eq:autos}, the classes over $[T]_k$ with a given type have total weight $(2^{m-1}|H_T|)^{-1}$ times the number of patterns of that type in $E_T$, and summing over strata gives $(2^{m-1}|\Gamma|)^{-1}$ times the number of pairs $(T,\epsilon)$ of that type. There are $\prod_d\binom{c_d}{m_d}$ divisors with degree partition $\lambda$ and $\prod_d\binom{m_d}{\beta_d}$ patterns of the given type on each, which proves \eqref{eq:typeweight}. Summing over all pairs, $|\Gamma|^{-1}$ times the number $q^5-q^3$ of divisors is $q^2$.
\end{proof}

Grouping the types by their trace \eqref{eq:trace} gives the number of classes with each value of $a(S)$. Substituting $x_1=z$, $y_1=z^{-1}$ and all other variables equal to one in $\Pi^+(\mathcal I_1+\cdots+\mathcal I_5)$ and expanding gives Table~\ref{tab:coeffs} in Appendix~\ref{sec:tables}, and Table~\ref{tab:small} evaluates it for small $q$.

\subsection{The limiting distributions}
The conjugacy classes of $W(D_5)$ are described by signed cycle types.

\begin{lemma}\label{lem:weyl}
Two elements of $W(D_5)$ are conjugate if and only if they have the same signed cycle type, and the types that occur are those with an even number of negative cycles, eighteen in all. The proportion of elements whose underlying permutation has cycle type $\lambda$, with $\beta_d$ negative cycles among the $m_d$ cycles of length $d$, is
\[
 \frac1{2^{m-1}\mathfrak z_\lambda}\prod_d\binom{m_d}{\beta_d},
\]
where $m$ is the number of cycles. Consequently this is $|C|/1920$ for the corresponding class $C$.
\end{lemma}
\begin{proof}
Conjugation in the group of all signed permutations preserves the signed cycle type. Conversely, given two elements of the same type, conjugate the underlying permutations by a permutation matching cycles of equal length and sign, and then conjugate by a diagonal sign change, which multiplies the sign at the $j$-th position of a cycle by the product of the changes at two consecutive positions and can therefore move all signs of each cycle to one position. The central element $-1$ has five sign changes, so the full signed group is $W(D_5)\times\{\pm1\}$, and conjugacy in it of two elements of $W(D_5)$ implies conjugacy in $W(D_5)$. The sign of an element of $W(D_5)$ is the product of its cycle signs, so the number of negative cycles is even. A uniform element of $W(D_5)$ has a uniform underlying permutation, of type $\lambda$ with probability $1/\mathfrak z_\lambda$, and an independent uniform even sign vector. Taking products of signs over the $m$ cycles is a surjective homomorphism from the even sign vectors to the cycle sign vectors with product one, so these are uniform among their $2^{m-1}$ values. Counting the possibilities gives eighteen types and the stated proportion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:distributions}]
By Lemma~\ref{lem:frobclass} the class $\kappa(S)$ corresponds to the Frobenius type of $S$, and $m(C)$ is the number $m$ of closed points of the singular divisor. Under uniform pencils, Lemma~\ref{lem:points} and Proposition~\ref{prop:exact} give the probability \eqref{eq:typeweight} divided by $q^2$. The binomials satisfy $\prod_d\binom{c_d}{m_d}=q^5/\mathfrak z_\lambda+O(q^4)$ by \eqref{eq:closedpoints}, so the probability is $(2^{m-1}\mathfrak z_\lambda)^{-1}\prod_d\binom{m_d}{\beta_d}+O(q^{-1})$, which is $|C|/1920+O(q^{-1})$ by Lemma~\ref{lem:weyl}. Under uniform classes, the number of classes of the type is the Burnside sum in the proof of Proposition~\ref{prop:exact}, which is Burnside's lemma \eqref{eq:orbitstab} for $\Gamma$ acting on the pairs $(T,\epsilon)$ of Lemma~\ref{lem:signs}. As in Theorem~\ref{th:reweight}(iv), whose limit it makes explicit, its identity term is $2^{m-1}$, the number of rational automorphisms of a general surface of the type, times the weight \eqref{eq:typeweight}, that is $q^2\cdot2^{m-1}|C|/1920+O(q)$. The other contributions are nonnegative and bounded by the nonidentity part of $\mathcal N_q$, which is $O(q)$ by Lemma~\ref{lem:global}, and $\mathcal N_q=3q^2+O(q)$. Dividing gives the second formula, and the constant $3$ is the number of orbits of $W(D_5)$ on the sixteen automorphisms of Lemma~\ref{lem:flips}, those with no, two or four signs $-1$. Grouping the classes by the trace \eqref{eq:trace} gives the table, from which the means and variances follow.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:quartic}]
Every geometric family is a union of the rational strata of Lemma~\ref{lem:signs}, so Lemma~\ref{lem:points} gives the mean $P$ in \ref{item:models} for the inverse-automorphism weight and for pencils, in every geometric family and on every stratum, and Corollary~\ref{cor:zetalines}(iii) gives the variance. Lemma~\ref{lem:bias} gives the inequality and the strictness assertion in \ref{item:classes}, and substituting Lemma~\ref{lem:global} into \eqref{eq:localbias} proves the global formula. For $q=5$ it gives $(\mathcal N_5,B_5)=(88,6)$, hence an excess of $30/88=15/44$. Since $B_q=q+O(1)$ and $\mathcal N_q=3q^2+O(q)$, the excess $qB_q/\mathcal N_q$ tends to $1/3$, whereas the excess $B_q/\mathcal N_q$ of the mean trace tends to zero.

In \ref{item:lines}, Corollary~\ref{cor:zetalines}(ii) gives the possible numbers of lines and the mean one on each stratum. A surface has a rational line exactly when all its signs are positive. For pencils this has probability $q^{-2}$ times the sum of \eqref{eq:typeweight} over the all-positive types, which tends to
\[
 \sum_{\lambda\vdash5}\frac{1}{2^{m-1}\mathfrak z_\lambda}=2\cdot\frac{1}{5!}\prod_{j=0}^4\Bigl(\frac12+j\Bigr)=\frac{63}{128},
\]
by the identity $\sum_\lambda x^{m}/\mathfrak z_\lambda=x(x+1)\cdots(x+4)/5!$ at $x=1/2$. For uniform classes, the all-positive pattern is fixed by $H_T$, so each stratum contains exactly one class with a rational line, and the probability is the number of strata divided by $\mathcal N_q$. By Burnside's lemma the number of strata is $|\Gamma|^{-1}\sum_h\#\{T:hT=T\}$, whose identity term is $(q^5-q^3)/(q^3-q)=q^2$ and whose other terms are bounded by the nonidentity part of $\mathcal N_q$, so the probability tends to $1/3$.
\end{proof}

Replacing every $p_{d,l}$ by $1$ in $\mathcal I_1+\cdots+\mathcal I_5$ shows in the same way that the number of strata is $q^2+q-1+[3\nmid q]+2[4\mid q-1]+D_q$, and half the value of $\Pi^+(\mathcal I_1+\cdots+\mathcal I_5)$ at $x_d=2$, $y_d=0$ is the total number of rational lines over all classes,
\[
 3q^2+5q-10+3[2\mid q]+8[3\mid q-1]+4[3\mid q+1]+12[4\mid q-1]+4D_q.
\]
On a stratum the class mean of the number of rational lines is $2^{m_T-1}/N_T\ge1$, because $c(h,T)\le m_T$ in \eqref{eq:strata}. The global class mean is the total divided by $\mathcal N_q$. It exceeds one for every $q$, since the difference between the total and $\mathcal N_q$ is $3q-6+2[2\mid q]+4[3\mid q-1]+2[3\mid q+1]+8[4\mid q-1]+3D_q>0$, and it tends to one.

A Frobenius type occurs over $k$ exactly when some reduced divisor has its degree partition, that is, when $\prod_d\binom{c_d}{m_d}>0$, since every sign pattern with product one then occurs. By \eqref{eq:closedpoints} this fails only for the partition $1^5$ when $q\le3$ and for $2+2+1$ when $q=2$, which excludes three types for $q=3$ and six for $q=2$. These are exactly the classes that Trepalin shows do not occur \cite[Theorem~1.4]{Trepalin}.

Our count of uniform classes in this section refines the count of $\PGL_2(k)$-orbits of Galois-invariant subsets of $\PP^1$ by L\'opez, Maisner, Nart and Xarles \cite{LMNX}. For smooth cubic surfaces, summing the counts of Das \cite[Corollary~1.2 and Table~2]{Das} gives the mean $q^2+q+1$ over all smooth cubic equations for every $q$, and Das proves that the mean number of rational lines on a smooth cubic surface is exactly one away from finitely many characteristics \cite[Corollary~1.6]{DasLines}. In the problem list of G\'omez-Gonz\'ales and Wolfson, Das states that the average number of lines on a del Pezzo surface of degree $d\ge3$ is one, except for $d=7$, asks for the average in degree one, and asks for a uniform proof for all degrees \cite[\S2.6, Problems~12 and~13]{GW}. Theorem~\ref{th:quartic}\ref{item:lines} proves the case $d=4$ for pencils at every $q$, and uniform isomorphism classes give a larger mean, as shown above.
\appendix
\section{Incidences and a zeta-function test}\label{sec:inc}
We compare the means at different parameters by counting incidences between labels and points, without assuming a common group action, for morphisms $Y\to T\to S$. At a rational parameter $s$ we sample labels $t\in T_s(k)$ and count points on $Y_t$. For a nonempty set of labels the uniform mean is $N(Y_s)/N(T_s)$, because each point of $Y_s(k)$ lies above a unique rational label.

\begin{theorem}\label{th:zetaintr}
Let $Y\to T\to S$ be morphisms of separated finite-type $k$-schemes. Put
\begin{equation}\label{eq:uv}
 U\coloneqq(Y\times_S Y)\times_k(T\times_S T),\qquad
 V\coloneqq(Y\times_S T)\times_k(Y\times_S T).
\end{equation}
Over each finite extension take all rational labels uniformly at each parameter with nonempty rational label set. The mean is independent of the rational parameter at every extension degree, allowing dependence on the degree, if and only if $U$ and $V$ have the same zeta function. It suffices to test degrees up to the sum of their geometric compactly supported $\ell$-adic Betti numbers, for any prime $\ell\nmid q$.
\end{theorem}

We use the weighted samples of \eqref{eq:totals}.

\begin{theorem}\label{th:inc}
Summing weights along the fibers of any map of labels preserves the mean if the point count is constant on each fiber. The means at all parameters of positive total weight are equal if and only if
\begin{equation}\label{eq:variance}
 \left(\sum_s a_s^2\right)\left(\sum_s b_s^2\right)=\left(\sum_s a_sb_s\right)^2.
\end{equation}
In the setting of Theorem~\ref{th:zetaintr}, take $S_0=S(k)$, $I_s=T_s(k)$ and $X_{s,t}=Y_t$, with all weights one. Then $M_s=N(Y_s)/N(T_s)$ wherever defined, and \eqref{eq:variance} is equivalent to $N(U)=N(V)$. The means are independent of the parameter over every $k_m$ if and only if $Z(U,z)=Z(V,z)$, and it suffices to test $1\le m\le B$ for any upper bound $B$ on the sum of the Betti numbers in Theorem~\ref{th:zetaintr}.
\end{theorem}
\begin{proof}
Grouping labels of equal count leaves both sums in \eqref{eq:totals} unchanged. For the comparison across parameters, the difference between the two sides of \eqref{eq:variance} is
\[
 \sum_{\{s,r\}\subset S_0,\ s\ne r}(a_sb_r-a_rb_s)^2,
\]
where each unordered pair occurs once. If $b_s=0$, then every weight at $s$ vanishes by nonnegativity, so $a_s=0$ and the terms involving $s$ vanish identically. The remaining terms vanish precisely when the defined ratios agree.

For unit weights each point of $Y_s(k)$ contributes once to $a_s$, at its image in $T_s(k)$, so $a_s=N(Y_s)$ and $b_s=N(T_s)$. Counting pairs of points with a common image in $S(k)$ gives
\[
 N(Y\times_S Y)=\sum_s a_s^2,\qquad
 N(T\times_S T)=\sum_s b_s^2,\qquad
 N(Y\times_S T)=\sum_s a_sb_s.
\]
Since products over $k$ multiply point counts, the two sides of \eqref{eq:variance} count $U(k)$ and $V(k)$. Over $k_m$ the same argument includes every $s\in S(k_m)$, and on taking formal logarithms, equality in all degrees is equivalent to equality of zeta functions.

Both schemes in \eqref{eq:uv} are separated of finite type, so collecting equal eigenvalues in their trace formulas \eqref{eq:traceformula} gives
\[
 N_m(U)-N_m(V)=\sum_{j=1}^r d_j\lambda_j^m,
\]
where the $\lambda_j\in\overline{\Qell}$ are distinct and nonzero and the integers $d_j$ are differences of algebraic multiplicities, counted with the sign of the cohomological degree. In particular $r\le B$. For $1\le m\le r$ the coefficient matrix has determinant
\[
 \det(\lambda_j^m)_{m,j=1}^r
 =\prod_j\lambda_j\prod_{i<j}(\lambda_j-\lambda_i)\ne0,
\]
so equality through degree $B$ forces every $d_j$ to vanish. The argument uses no semisimplicity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:zetaintr}]
Apply Theorem~\ref{th:inc} with $B$ equal to the total dimension of the compactly supported cohomology of $U_{\kb}$ and $V_{\kb}$.
\end{proof}

Nonnegativity matters. Counts $(2,1)$ with weights $(1,-1)$ give $(a_s,b_s)=(1,0)$, and adjoining a parameter with totals $(1,1)$ violates \eqref{eq:variance}, although only one mean is defined. The extension test concerns the full set of rational labels over each extension. Through the composite $Y\times_T T'\to T'\to S$ it also covers multiplicities given by rational lifts along a separated finite-type morphism $T'\to T$.

Sometimes a geometric decomposition gives the common mean directly. Suppose $Y$ has a finite locally closed stratification over $S$ whose strata are Zariski locally trivial affine-space bundles of ranks $d_j$ over $T\times_k B_j$, with $B_j$ fixed finite-type $k$-schemes. Each rational base point of the $j$-th bundle has $q^{d_j}$ rational lifts, so dividing the sum of the stratum counts by $N(T_s)$ gives $M_s=\sum_j q^{d_j}N(B_j)$.

For two parameters already rational over $k$ the spectra can be compared directly. Write $L(\mathcal W)$ for the formal sum of the nonzero eigenvalues in \eqref{eq:traceformula}, collected with algebraic multiplicities weighted by $(-1)^i$ in degree $i$, and multiply formal sums distributively, with $[\lambda][\lambda']=[\lambda\lambda']$. Let $s,r\in S(k)$ have nonempty rational label fibers. Their means, computed with all labels rational over $k_m$, agree for every $m$ if and only if
\begin{equation}\label{eq:spectra}
 L(Y_s)L(T_r)=L(Y_r)L(T_s).
\end{equation}
Indeed, the two denominators remain positive under extension, and after cross-multiplication the difference of the two products of counts is the $m$-th power sum of the difference in \eqref{eq:spectra}, so the determinant argument in Theorem~\ref{th:inc} proves the equivalence. This test compares only $s$ and $r$, whereas \eqref{eq:uv} also accounts for parameters that become rational only over extensions.

\section{Tables of classes}\label{sec:tables}
This appendix records the numbers of $k$-isomorphism classes of smooth quartic del Pezzo surfaces with each trace $a(S)$, obtained from Proposition~\ref{prop:exact} as explained after it.

\begin{table}[h]
\renewcommand{\arraystretch}{1.25}
\[
\begin{array}{r|rrrrrrrr}
 a&q^2&q&1&[2\mid q]&[3\mid q-1]&[3\mid q+1]&[4\mid q-1]&D_q\\ \hline
 -2&\frac18&\frac1{12}&-\frac38&\frac38&\frac23&\frac13&\frac12&0\\
 -1&\frac16&\frac16&0&0&\frac23&0&0&0\\
 0&\frac34&\frac12&-\frac54&\frac14&0&0&1&0\\
 1&\frac{13}{15}&0&\frac15&0&\frac43&\frac43&0&\frac45\\
 2&\frac56&\frac56&-2&0&\frac13&0&2&0\\
 3&\frac16&\frac16&0&0&\frac23&0&0&0\\
 4&\frac1{12}&\frac16&-\frac14&\frac14&0&\frac13&0&0\\
 6&\frac1{120}&\frac1{12}&-\frac{13}{40}&\frac18&\frac13&0&\frac12&\frac15
\end{array}
\]
\caption{The number of $k$-isomorphism classes with $a(S)=a$ is the sum of the entries in row $a$ multiplied by the quantities heading the columns.}\label{tab:coeffs}
\end{table}

\begin{table}[h]
\renewcommand{\arraystretch}{1.2}
\[
\begin{array}{r|rrrrrrrr|r|l}
 q\backslash a&-2&-1&0&1&2&3&4&6&\mathcal N_q&\text{class mean of }N(S)\\ \hline
 2&1&1&3&5&3&1&1&0&15&7\\
 3&1&2&7&8&8&2&1&0&29&13+3/29\\
 4&3&4&13&17&15&4&2&1&59&21+16/59\\
 5&4&5&21&24&25&5&3&1&88&31+15/44\\
 7&7&10&39&44&45&10&5&1&161&57+5/23
\end{array}
\]
\caption{Numbers of $k$-isomorphism classes of smooth quartic del Pezzo surfaces over $\F_q$ with each trace $a(S)$.}\label{tab:small}
\end{table}

\end{document}